\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\trdist}{D_{\mathrm{rel}}}
\newcommand{\pa}{\boldsymbol{\sigma}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\lab}{\mathrm{lab}}
\newcommand{\Tr}{\operatorname{Tr}}

\newtheorem{example}[theorem]{Example}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Predicting Quantum Dynamics from Static Data with Hidden Subsystems},pdfsubject={Hamiltonian learning, hidden locality and sample complexity},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Predicting Quantum Dynamics from Static Data\\[.15em] with Hidden Subsystems}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
How many equilibrium samples suffice to predict quantum dynamics
when the physical subsystems are hidden? We consider two Gibbs
settings with separately unknown temperatures and a one-site
control. An auxiliary source supplies two copies of the same
random product state in hidden coordinates and discards the label.
Given these pairs and a nonzero signed calibration of the control,
a nonzero interaction determines the ratio of inverse temperatures
and hence the energy scale. We study minimax copy counts at fixed small
error. On a transverse-field Ising chain with a two-angle
embedding, let the inverse temperatures be independently unknown
in $[t,2t]$ for fixed sufficiently small $t>0$. Thermal samples
alone cost $\exp(\Theta(N))$ copies even for either of two
specified queries. With pairs, single-qubit Pauli measurements
suffice with $\Theta(1)$ copies for either query and
$\Theta(\log N)$ for uniform prediction. Two predetermined
temperature scales reduce the thermal-only cost to $\Theta(N)$
for both tasks. In the fixed interval a homogeneous
chain attains the worst-case exponential rate
$8t^2-4t^3+O(t^4)$ for the specified parameter intervals.
With extensive infinite-temperature energy variance and the
stated calibration, the minimum embedding depth for an exponential
gap at fixed high temperature is logarithmic with unrestricted
connectivity and linear on an aligned nearest-neighbor line.
For arbitrary embeddings of bounded-degree two-body models under
these assumptions, uniform prediction takes $4^{N+o(N)}$ copies
with pairs and $4^N\exp(\Theta(N))$ with thermal samples alone.
We count both systems in each pair. The general upper bound allows
collective measurements and unrestricted computation.
\end{abstract}

\section{Introduction}

A laboratory is given equilibrium samples of a quantum system before
and after a static field is applied. It must predict the outcome of
a new experiment in which an input is prepared, allowed to evolve
under the original Hamiltonian, and measured at a prescribed time.
No time evolution is available during training. If the temperature
is known, the logarithm of the exact Gibbs matrix already determines
the Hamiltonian up to an additive scalar. What can the laboratory
infer from finitely many copies when it does not know which of its
observables act on individual physical sites?

Consider a rotation of the first spin through an angle controlled by
the magnetization of the other spins. At high but fixed temperature,
a weak bias on each of many spins can make the region in which the
angle changes exponentially unlikely. The same region may have
substantial weight in the experiment to be predicted. Our example
keeps a transverse field on every site. In particular, the control
magnetization does not commute with the Hamiltonian. The statistical
lower bound must account for coherences between different
magnetizations.

We give the laboratory a second kind of static information.
A source draws a pure product state by choosing an independent
uniform Pauli eigenstate at each hidden site and supplies two copies
of this draw in laboratory coordinates. It discards the choices.
Either register alone is maximally mixed. Their joint statistics
reveal how the same preparations are related across the two
registers. In our chain the relative rotation can be detected by
measuring one target in $Y$, the other in $Z$, and reading the
control signs. The Gibbs data determine the common angle and local
couplings. Table~\ref{tab:cost} summarizes the distinction between
the two resources.

\begin{table}[t]
\centering\small
\caption{Minimax numbers of physical systems for the noncommuting
chain, at fixed sufficiently small error. Both groups know the form
of the embedding. The last row permits several high-temperature scales
during one training run. Two predetermined scales suffice.}\label{tab:cost}
\vspace{3pt}
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
 &\multicolumn{2}{c}{One specified query}&\multicolumn{2}{c}{Uniform prediction}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Temperature choice & Thermal & With pairs & Thermal & With pairs\\
\midrule
Fixed high temperature & $e^{\Theta(N)}$ & $\Theta(1)$ & $e^{\Theta(N)}$ & $\Theta(\log N)$\\
One optimized scale & $\Theta(N)$ & $\Theta(1)$ &
$\Theta(\frac{N\log N}{\log\log N})$ & $\Theta(\log N)$\\
Adaptive scales & $\Theta(N)$ & $\Theta(1)$ & $\Theta(N)$ & $\Theta(\log N)$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Relation to the Relational Dynamics project.}
The author's \emph{Relational Dynamics} monograph
\cite[Theorem~5.7]{RD} recovers the sites and a Hamiltonian
line from an invariant preparation moment and a separate stationary
state under genericity assumptions. The distinction between a
conserved quantity and a physical generator also appears in
\cite[Secs.~81--82]{QR}. Here we assume finite-dimensional complex
quantum mechanics, closed evolution, a time unit and a calibrated
additive control. We ask how many samples suffice to predict a
probability in fixed laboratory coordinates.

Companion papers study identifiability and continuity of the
site algebras \cite{Hidden} and optimal marginal order for a
stationary state with known sites \cite{Stationary}. A separate
distance law \cite{Distance} concerns a known chain with a
calibrated endpoint and equal mode polarizations in each setting.
Here the embedding is hidden and the two equilibrium inputs obey
Gibbs laws. We give a self-contained argument for the paired source.

\paragraph{Two distinct statistical regimes.}
For a general hidden embedding the number of real parameters can
already be of order $4^N$. We prove lower bounds by varying the
embedding on a large subspace of small Gibbs weight shared by the
two settings. To obtain an upper bound we first learn a projection
in the two-register space. We then condition on one register of
fresh pairs to improve the recovered axes from mean-square to
operator norm accuracy. This step avoids a dimension factor in
passing between norms. The chain comparison restricts the embedding
to a family with two angles. It shows how an exponential gap can
persist for a single query even when few parameters describe the
embedding. Section~\ref{sec:depth} quantifies how far
a circuit must spread local terms to produce this cost. The minimum
depth orders are logarithmic with unrestricted connectivity and
linear on an aligned line, allowing clean work qubits.

\paragraph{Where the thermal information resides.}
The most informative rare outcomes occur near the magnetization at
which the rotation starts to change. Theorem~\ref{thm:sharp} relates
the optimal cost to the probability of reaching this region. It
uses two observables whose mean ratio recovers the angle without
knowing the temperature. Their spectral measurements can couple
wires within one system. Single-qubit Pauli measurements suffice
for Table~\ref{tab:cost} and attain the sharper order at each fixed
high temperature. Whether they attain it uniformly as the inverse
temperature tends to zero remains open.
Theorem~\ref{thm:pressure} identifies a homogeneous chain giving
the worst-case exponential rate, the correction of order $\sqrt N$
and the logarithmic term at fixed high temperature.

\paragraph{Related work.}
Operational algebras can specify a tensor product structure
\cite{zll}. Cotler, Penington and Ranard study how much locality can
be inferred from a spectrum \cite{CPR}. Our comparison holds the
laboratory input and effect fixed as the embedding varies.
Unitarily equivalent generators can give different answers to such
a query. Haug uses two-copy Bell samples to recover product blocks
of a Clifford-scrambled state \cite{haug}. Here the product draw
changes from pair to pair, and our target is a dynamical probability.
Bairey, Arad and Lindner recover local Hamiltonians from
local measurements of stationary states \cite{BAL}. Evans, Harper
and Flammia use multiple controls and incorporate calibration
information in Hamiltonian learning \cite{EHF}. We use a Gibbs law
and allow independent unknown temperatures in the two settings.

For a known set of sites, Haah, Kothari and Tang prove the optimal
high-temperature coefficient learning rate and an efficient inversion
algorithm \cite{HKT}. We use their convergent local expansion, including
a spatially weighted consequence for a single query. Anshu et al.\ relate
thermal inversion to variance and strong convexity \cite{AAKS}.
Further results cover learning at arbitrary fixed inverse temperature
and the use of local Gibbs data \cite{BLMT,CAN}. Kim and
Garc\'ia-Pintos \cite[Theorem~1]{KGP} give optimal learning
bounds at any fixed temperature for finite-range chains in the
measurement coordinates. In \eqref{eq:embedding} a local interaction
in the hidden chain can act on a growing number of laboratory
wires. The thermal lower bound survives disclosure of both
temperatures, isolating the role of these hidden coordinates.
We also use ideas from collective state estimation \cite{Keyl,Relative},
minimax shadow tomography \cite{PGS} and local randomized measurements
\cite{HKP}. Both sides of our comparison may use collective
measurements. What changes is the preparation source available to them.
\section{Experiments and main results}\label{sec:setup}

\subsection{A common laboratory and two sources of static information}

Put $D=2^N$, $\tau=\Tr/D$, and $\norm A_2^2=\tau(A^\dagger A)$.
We write $\norm A_{S_p}$ for the ordinary, unnormalized Schatten
norms and $\norm A_\infty$ for operator norm. All logarithms are
natural unless a base is specified. Write
$\trdist(\rho\Vert\sigma)=\Tr\rho(\log\rho-\log\sigma)$ for quantum
relative entropy when $\supp\rho\subseteq\supp\sigma$, and $+\infty$ otherwise. In hidden coordinates let
\begin{equation}\label{eq:model}
 H=\sum_i b_i\cdot\pa_i+
     \sum_{\{i,j\}\in G,\ i<j}\pa_i^{\mathsf T} J_{ij}\pa_j,
 \qquad V=v\cdot\pa_a,\qquad K_s=H+sV,\quad s=0,1 .
\end{equation}
Here $\pa_i=(\sigma_i^x,\sigma_i^y,\sigma_i^z)^{\mathsf T}$ and
all coefficients are real. The graph has maximum degree $d$.
The field norms $|b_i|$, control norm $|v|$ and Frobenius bond norms are at most $M$.
At least one bond satisfies $\norm{J_{ij}}_F\ge j_*>0$. We choose
traceless representatives and units with $\hbar=1$.
An unknown unitary $U$ maps these qubits into the laboratory.
A true site is the conjugate by $U$ of one qubit matrix algebra.
We suppress $U$ whenever we work in the true coordinates, and use
a subscript $\lab$ when the distinction matters.

The graph, the control site $a$ and the individual coefficients can
all be unknown. The learner receives a laboratory Hermitian matrix
$B$ with $\norm B_\infty\le1$ and one exact signed reading
\begin{equation}\label{eq:calibration}
 \ell=\tau(B V_{\lab}),\qquad |\ell|\ge\ell_*>0,\qquad
 V_{\lab}=UVU^\dagger .
\end{equation}
The same reading is supplied in both experiments. Both have access to
independent copies from either of two sources with states
\[
  U\rho_sU^\dagger,\qquad
  \rho_s=e^{-\beta_s K_s}/\Tr e^{-\beta_s K_s}.
\]
The positive inverse temperatures may be different or equal. Except
where specified, they are unknown constants in
$[c_0t,C_0t]$ for a given scale $0<t\le t_0$. All structural bounds
are fixed independently of $N$. The high-temperature threshold $t_0$
is sufficiently small in terms of those bounds.

The augmented experiment also supplies independent pairs. A single
draw consists of one independently chosen, uniformly distributed
Pauli eigenstate at each site. The two registers receive the same
draw, both transformed by $U$. The labels are unavailable. With
corresponding wires grouped in the tensor product, their average is
\begin{equation}\label{eq:omega}
 \Omega=(U\otimes U)\left(\bigotimes_{i=1}^N
                 \frac{P_{\rm sym}^{(i)}}3\right)(U\otimes U)^\dagger
        =P/R,\qquad R=3^N,\qquad P_{\rm sym}=(I+\mathrm{Swap})/2.
\end{equation}
This follows from the zero mean and covariance $I_3/3$ of the local
Bloch vector. A source could prepare the pair from a common internal
classical label. There is no request to clone an unknown state.

\paragraph{Cost and prediction.}
Each thermal sample costs one physical system and each pair costs
two, including discarded samples. Source choices are classical and
may depend on earlier results. The learner may store quantum registers,
perform arbitrary joint measurements and use unlimited computation.
There is no coherent query across sources and no access to time
evolution. Training produces a classical predictor. For laboratory
matrices $\xi$ and $E$, the answer sought is
\begin{equation}\label{eq:query}
 p(\xi,E,z)=\Tr(\xi e^{izH_{\lab}} E e^{-izH_{\lab}}),
 \qquad H_{\lab}=UHU^\dagger,\quad |z|\le T.
\end{equation}
Here $T>0$ is fixed, $\xi$ is a density matrix, and $0\le E\le I$
belongs to one true site, whose label need not be supplied.
The query includes the matrices themselves and incurs no training
cost. For \emph{uniform prediction}, with probability at least $2/3$
one predictor must have error at most $\gamma$ on every allowed query
at once. A \emph{fixed query} is specified before training and requires
that guarantee only for the specified probability. No further samples
are available after training.

\subsection{Arbitrary embeddings}

The infinite-temperature energy variance and its scale are
\[
 S=\tau H^2=\sum_i|b_i|^2+\sum_{ij\in G}\norm{J_{ij}}_F^2,\qquad
 S_0\le S\le 2S_0,\qquad x=S_0t^2 .
\]
Take $S_0\ge j_*^2$ and assume the class is nonempty. Write $n_+$ and
$n_-$ for the smallest worst-case budgets for uniform prediction with
and without pairs. Constants $c,C$ may change between occurrences and
depend on the fixed bounds and $T$.

\begin{theorem}[Arbitrary hidden tensor product structures]\label{thm:general}
For all sufficiently large $N$ and $0<\gamma\le\gamma_0$,
\begin{align}
 cD^2\ \le\ n_+&\le
 \frac{C D^2N^2}{\gamma^2t^2}
 \left[\log^4(2N)+\frac1N\log\frac{e\sqrt N}{\gamma t}\right],
 \label{eq:general-plus}\\
 n_-&\ge cD^2\,e^{cx}/x .\label{eq:general-minus}
\end{align}
When $S_0$ exceeds a fixed constant, or when the baseline inverse
temperature is known, we also have
\begin{equation}\label{eq:general-thermal-upper}
 n_-\le C D^2(\gamma t)^{-2} e^{CNt}.
\end{equation}
These assertions hold for all inputs, for pure inputs alone, or for
$\norm{D\xi}_\infty\le2$ alone. The two lower bounds hold on the
embedding orbit of any admissible reference model, even with the
hidden coefficients, both temperatures and the full laboratory
control disclosed. They use a single common effect and time and a
finite family of input states.
\end{theorem}

For $S_0\asymp N$ and fixed sufficiently small $t,\gamma>0$ the bounds
give
\[
 n_+=4^{N+o(N)},\qquad n_-=4^N\exp(\Theta(N)).
\]
In particular the ratio is exponentially large, and even the
augmented task has exponential cost. We prove
\eqref{eq:general-thermal-upper} in Section~\ref{sec:exact}, the
augmented upper bound in Section~\ref{sec:upper} and the two lower
bounds in Section~\ref{sec:lower}. The uniform success event matters
for the general lower bounds.
\subsection{A noncommuting chain with two unknown embedding angles}
\label{sec:chain-model}

Our second comparison uses a much smaller family of embeddings.
The chain has $S\asymp N$ and we allow the full parameter box
without imposing a single window $[S_0,2S_0]$.
It will give a separation even for a single experiment specified before
training. In this family write $X_j,Y_j,Z_j$ for the laboratory Pauli
matrices on wire $j$. As before, write $K_s=H+sV$ for the
Hamiltonians \emph{before} embedding. Take
\begin{equation}\label{eq:chain}
 H=JZ_1 Z_2+\sum_{j=2}^N h_j Z_j+
   \sum_{j=2}^{N-1}g_j Z_j Z_{j+1}-\sum_{j=1}^N b_j X_j,
 \qquad V=Z_2 ,
\end{equation}
where $J,h_j\in[1,2]$, $g_j\in[1/8,1/4]$ and
$b_j\in[1/4,1/2]$ are unknown. Every bond has a nonzero commutator
with a transverse field at either endpoint. The control $V$ is known.
Put $m=N-2$ and set
\begin{equation}\label{eq:clip}
 M_z=\sum_{j=3}^N Z_j,\qquad
 f(u)=\max\{0,\min\{1,(1+u)/2\}\},\qquad F=f(M_z/\sqrt m).
\end{equation}
The laboratory embedding, common to both thermal sources and the
paired source, is
\begin{equation}\label{eq:embedding}
 W=\exp\big(iX_1(\phi+\theta F)\big),
 \qquad |\phi|,|\theta|\le\pi/8 .
\end{equation}
Both groups know this form and the axis convention. Neither knows
the angles. The control and the effect $E=(I+X_1)/2$ are invariant
under $W$. For a single query fix this $E$,
$z_*=\min\{T,z_0\}$ for a sufficiently small absolute constant
$z_0>0$, and either of the two laboratory inputs
\begin{equation}\label{eq:two-inputs}
 \xi_{\mathrm p}=|0^N\rangle\langle 0^N|,\qquad
 \xi_{\mathrm b}=(I+Z_1Z_2)/D .
\end{equation}
The first is a product state in every candidate decomposition,
since its control string has a definite $F$. The
second obeys $\norm{D\xi_{\mathrm b}}_\infty=2$. For uniform prediction
we use the full query class defined above.

\begin{theorem}[Prediction on a transverse-field chain]\label{thm:chain}
For the family \eqref{eq:chain}--\eqref{eq:embedding}, take
$\beta_0,\beta_1\in[t,2t]$ independently unknown, $0<t\le t_0$,
$0<\gamma\le\gamma_0$ and $N$ sufficiently large. Here $t_0,\gamma_0$
are sufficiently small constants, with $\gamma_0$ chosen after
$z_*$. Write $L=1$ for either fixed query
and $L=\log N$ for uniform prediction. Denote the respective minimax
copy counts on this family by $M_+$ and $M_-$. Then
\begin{align}
 M_+&\asymp \frac{L}{\gamma^2 t^2},\label{eq:chain-plus}\\
 \frac{c}{\gamma^2 t^2}\big(L+e^{cNt^2}\big)
 &\le M_-\le
 \frac{C}{\gamma^2 t^2}\big(L+e^{CNt^2}\big).
 \label{eq:chain-minus}
\end{align}
The bounds hold with the same orders for uniform prediction restricted
to pure inputs or to $\norm{D\xi}_\infty\le 2$.

If one may request separate batches at different scales $t\in(0,t_0]$,
with a stable inverse temperature in $[t,2t]$ for each setting
within a batch, then
\begin{equation}\label{eq:adaptive}
 M_+\asymp L/\gamma^2,\qquad M_-\asymp N/\gamma^2 .
\end{equation}
All upper bounds in this theorem use only single-qubit Pauli
measurements on laboratory wires. The lower bounds allow joint measurements, quantum memory and
classical adaptive choice of the source, even with the actual
temperatures disclosed.
\end{theorem}

Our proof appears in Section~\ref{sec:transverse}. The clipping in
\eqref{eq:clip} has two roles. Most thermal weight at fixed small
positive inverse temperature lies on the plateau $F=0$. A single spin
flip changes $F$ by at most $m^{-1/2}$. The second property controls
the total contribution of the $m$ noncommuting transverse fields to
distinguishability when the temperature can change.

\begin{corollary}[One optimized scale]\label{cor:one-scale}
If each group may optimize a single common temperature scale for the
two settings, chosen before sampling and possibly at random,
the paired experiment needs $\Theta(L/\gamma^2)$ copies.
The thermal experiment needs $\Theta(N/\gamma^2)$ for a fixed query
and $\Theta(N\log N/(\gamma^2\log\log N))$ for uniform prediction.
\end{corollary}
\begin{proof}
Substitute $y=Nt^2$ in \eqref{eq:chain-minus}. For $L=1$ take $y=1$
and use $\inf_{y>0}e^{cy}/y>0$. For $L=\log N$ take
$y=(2C)^{-1}\log\log N$ for the upper bound. For the lower bound
use the $L/y$ term up to $y=(2/c)\log\log N$, then use the increasing
function $e^{cy}/y$ beyond this point.

For randomized scales the adaptive lower bounds cover all cases
except uniform thermal prediction. In this case take both inverse
temperatures equal to the requested $t$, disclosed to the learner.
Suppose the budget is at most $aN\log N/(\gamma^2\log\log N)$
for a small constant $a$. If $y\le(2/c)\log\log N$ with probability
at least $1/2$, use the uniform prior on field perturbations in
Section~\ref{sec:field-packing}. At every such scale the information
is at most $Ca\log N$, hence the conditional average error is at least
$3/4$ by Fano's inequality for small $a$ and large $N$.
Otherwise use four equally likely angles $\theta=kC_T'\gamma$,
$0\le k\le3$, with $\phi=0$ and fixed interior couplings.
Equation~\eqref{eq:slopes} and its second derivative estimate separate
all four answers by more than $2\gamma$ for large $C_T'$ and small
$\gamma_0$, since the sine has derivative bounded below near zero.
On the larger scales \eqref{eq:angle-info} bounds the output relative
entropy to the zero-angle law by
$Ca(\log N)y e^{-cy}/\log\log N=O(a/\log N)$, taking $c$ to be
the exponent constant there. Pinsker's inequality bounds the average
success probability by $1/4+o(1)$ on those scales. Each prior is
independent of the realized scale. In either case the unconditional
average error is at least $3/8-o(1)>1/3$.
\end{proof}
\section{Identifiability and calibration}\label{sec:exact}

\subsection{What exact data determine}

The paired source determines the physical sites in the present
model by a short argument from \cite{RD,Hidden}. On Hermitian
laboratory matrices form the real-linear map
\[
 \mathcal C(A)=D\Tr_1((A\otimes I)\Omega).
\]
In hidden coordinates it acts on Pauli words of weight $j$ by
$3^{-j}$. This follows by tensoring the single-site swap identity
$\mathcal C_1(A)=(A+\Tr(A)I)/3$. The eigenspace for $1/3$, with
bracket $[A,B]/(2i)$, is the direct sum of the single-site traceless
Lie algebras. Each is simple. Any simple ideal with a nonzero
component on a given site contains that site's algebra, by bracketing
with the site and using simplicity. Thus the minimal nonzero ideals
recover the individual sites up to order, and adjoining the identity
recovers their matrix algebras. Choices of oriented Pauli axes on
those sites do not affect laboratory predictions.

For a full-rank state $\omega$ let
$\Lambda(\omega)=-\log\omega+\tau(\log\omega)I$. Write
$A_s=\Lambda(U\rho_s U^\dagger)=\beta_s (K_s)_{\lab}$.
In the next proposition all matrices refer to the laboratory.

\begin{proposition}[A scalar test for calibration]\label{prop:scale}
In this proposition we drop the lower bounds on the bond strength
and the energy variance, so the interaction may vanish. For $q>0$ set
\[
 L(q)=A_1-qA_0,\qquad b(q)=\tau(B L(q))/\ell .
\]
Retain exactly those $q$ for which $b(q)>0$, $L(q)$ is supported
on a single recovered site and the candidate below satisfies
all other model constraints.
\begin{equation}\label{eq:q}
 \beta_1=b(q),\qquad \beta_0=b(q)/q,\qquad
 V_{\lab}=L(q)/b(q),\qquad H_{\lab}=qA_0/b(q).
\end{equation}
This list is the entire solution set. When $A_0\ne0$, the generator
is unique if and only if $q/b(q)$ is constant on the retained set.
In particular one nonzero pure two-site component suffices for
uniqueness of the generator, both temperatures and the control.
\end{proposition}
\begin{proof}
Any solution has $q=\beta_1/\beta_0$ and $L(q)=\beta_1 V_{\lab}$.
Equation~\eqref{eq:calibration} gives $b(q)=\beta_1$. Conversely
substitution into the two centered logarithms gives both thermal
states and the same signed reading. For the last assertion, project
onto the span of pure two-site terms, writing this projection as
$\Pi_2$. Then $\Pi_2 A_1=q\Pi_2 A_0$, which fixes $q$ when the projected baseline is nonzero.
\end{proof}

The criterion does not require high temperature. Even if only the
one- and two-site means in the recovered frame are given, they fix
each exponent within the two-body family. For two Gibbs states with
these means equal, the symmetrized relative entropy is the trace
pairing of the difference of states with the difference of their
logarithms. The pairing vanishes because the logarithms lie in the
span of the measured terms and the identity. Both states coincide.
Without a physical scale, simultaneous rescaling of the energies and
inverse rescaling of the temperatures preserves the data whenever
the parameter ranges allow it.

If the whole control is known, the centered logarithms alone obey
$V_{\lab}=A_1/\beta_1-A_0/\beta_0$. For linearly independent
$A_0,A_1$ the two factors are unique without paired preparations.
In the model \eqref{eq:model} independence follows from the nonzero
bond and the nonzero one-site control. This observation explains why
a sample lower bound with disclosed control is meaningful.

\subsection{Thermal inversion without site coordinates}

We establish a stability estimate when only the scalar reading is
given. In this subsection suppress laboratory subscripts and use
primes for a second admissible model. Its sites may differ from the
first model's sites.

\begin{lemma}\label{lem:cal-stab}
Suppose the models share $B,\ell$ and any disclosed baseline
inverse temperature. Suppose both centered logarithms have discrepancies at most
$\delta\le t$ in operator norm. For sufficiently large $S_0$,
\[
 |\beta_0-\beta'_0|+|\beta_1-\beta'_1|\le C\delta .
\]
For any true one-site effect $E$ of the first model,
$\sup_{|z|\le T}\norm{E_H(z)-E_{H'}(z)}_\infty\le C_T\delta/t$,
where $E_H(z)=e^{izH}Ee^{-izH}$. The latter estimate holds for all
$S_0$ if the baseline temperature is known.
\end{lemma}
\begin{proof}
Let $q'=\beta'_1/\beta'_0$ and $h=\beta_1-q'\beta_0$.
The two matrices $P=\beta_1 V+hH$ and $P'=\beta'_1 V'$ differ in
operator norm by $O(\delta)$ by subtracting $q'$ times the baseline
logarithm from the second logarithm. Hence both have operator norm
$O(t)$ and $\norm{P^2-(P')^2}_2\le Ct\delta$. The crucial property
is that $(P')^2$ is scalar even in the first model's coordinates.

Decompose $H=A+J_a$ into terms avoiding and touching the first
control site $a$. We have $\norm{J_a}_\infty\le C$,
$\norm A_2^2\ge S_0-C$ and $A$ acts trivially on $a$. Also $|h|\le Ct$.
Writing $P_0=\beta_1 V+hA$ gives
$\norm{P^2-P_0^2}_2\le Ct|h|$. Orthogonally project
$P_0^2-(P')^2$ onto the part traceless at $a$. The result is
$2\beta_1 h VA$, since $V^2$ is scalar. Thus
\[
 2\beta_1 |h|\norm V_2\norm A_2
 \le Ct(\delta+|h|).
\]
Absorbing the last term gives $|h|\sqrt{S_0}\le C\delta$.
Consequently $\norm{\beta_1 V-\beta'_1V'}_2\le C\delta$.
Pairing with $B$ and using the common nonzero $\ell$ controls
$\beta_1-\beta'_1$. The identity defining $h$ then controls
$\beta_0-\beta'_0$.

Compare the evolution for $H'$ to that for $(\beta_0/\beta'_0)H$.
The generator discrepancy is at most $\delta/\beta'_0$. Duhamel's
formula costs at most $2T\delta/\beta'_0$ in effect norm.
The remaining change of time costs at most
$T|1-\beta_0/\beta'_0|\norm{[H,E]}_\infty$, with commutator bounded
by locality. If the baseline temperature is known the second step
vanishes.
\end{proof}

\begin{proof}[Proof of \eqref{eq:general-thermal-upper}]
Every thermal state in the class has minimum eigenvalue at least
$D^{-1}e^{-CNt}$ by $\norm{K_s}_\infty\le CN$. The relative-error
tomography bound of \cite[Theorem~1.3]{Relative} gives, simultaneously
for unit vectors $v$ with probability at least $0.99$,
\[
 |v^\dagger(\widehat\rho-\rho)v|
 \le C\sqrt{(D/n)(v^\dagger\rho v+D/n)}.
\]
With $n\ge C D^2 e^{CNt}/u^2$ copies per setting this is at most
$u v^\dagger\rho v$ for $0<u<1/2$. Choose one admissible
model whose two laboratory predictions satisfy
$(1-u)\rho'_s\preceq\widehat\rho_s\preceq(1+u)\rho'_s$
in both settings. The truth is feasible.
By operator monotonicity of $\log$, the two fitted centered logarithms
are within $Cu$ of the true ones in operator norm. Apply
Lemma~\ref{lem:cal-stab} with $u=c_T\gamma t$.
\end{proof}

\begin{example}[A scalar reading alone can fail at bounded variance]
\label{ex:ambiguity}
Take $H=Z_1Z_2$, $V=B=X_1$, $\ell=1$, and set
\[
 a=6/5,\quad H'=aH,\quad V'=X_1+(1-a)Z_1Z_2,\quad
 \beta'_0=\beta_0/a,\quad\beta'_1=\beta_1 .
\]
Both Gibbs matrices and the reading are unchanged. With
$\tan\varphi=1-a$, $|\varphi|<\pi/2$, let
$U'=\exp(i\varphi Y_1Z_2/2)$. Then
$V'=U'X_1(U')^\dagger/\cos\varphi$ and
$(U')^\dagger H'U'=a(\cos\varphi\,Z_1Z_2+\sin\varphi\,X_1)$.
Thus both controls are single-site in their own decompositions,
and both models have a strong interaction. Take
$\beta_0=\beta_1=3t/2$ and bounds $[t,2t]$, $S_0=j_*=1$, $M=2$.
The common effect $(I+Y_1)/2$ and input $(I+X_1Z_2)/D$ give
initial probability derivatives $1$ and $a$. Adding idle sites
makes $N$ arbitrary while $S$ stays bounded. The example allows
different controls with a common scalar reading. It does not apply
when the full control is supplied.
\end{example}
\section{Learning the hidden axes from paired preparations}\label{sec:upper}

The two-copy state acts on a space of dimension $D^2$. We first locate
its support within a family parametrized by a single unitary on
$\mathbb C^D$. This gives the axes in normalized Hilbert--Schmidt norm.
Conditional measurements on fresh pairs then give operator norm
control. Both steps use the same unlabelled source.

\subsection{Estimating the support}

Write $\Omega=P/R$, with $R=3^N$. For two possible supports define
\[
 L(P,Q)=1-\Tr(PQ)/R=\norm{P-Q}_{S_2}^2/(2R).
\]
The following argument uses the passage from a prior to a worst-case
measurement as in \cite{PGS}. The measurement here is defined by the
derivative of the matrix logarithm.

\begin{lemma}\label{lem:orbit-measure}
For $0<h<1/2$, a collective measurement on at most
$C D^2h^{-2}\log(e/h)$ pairs returns a support $\widehat P$ on the
orbit of $P$, together with a corresponding decomposition, such that
$\norm{P-\widehat P}_{S_2}\le h\sqrt R$ with probability at least $0.97$.
\end{lemma}
\begin{proof}
Consider a finite list of normalized projections $\omega_i=P_i/R$
and a prior $(p_i)$. Set $\Sigma_k=\sum_i p_i\omega_i^{\otimes k}$
with $\Sigma_0=1$. On the support of $\Sigma$ write
\[
 \mathcal T_\Sigma(A)=\int_0^\infty
 (\Sigma+uI)^{-1}A(\Sigma+uI)^{-1}\,du .
\]
This derivative of $\log$ is a positive map taking $\Sigma$ to $I$.
For $k=0$ all zeroth powers and $\Sigma_0$ are the scalar one.
Choose $k$ uniformly from $0,\ldots,m-1$. On the first $k$ pairs
measure the POVM with effects
$M_j=\mathcal T_{\Sigma_k}(p_j\omega_j^{\otimes k})$,
completed arbitrarily off the support.

Fix $i$ with $p_i>0$, and put $\eta_i=\omega_i^{\otimes k}$ and
$A_i=\sum_j p_j\omega_j^{\otimes k}\Tr(P_i\omega_j)$.
Applying the binary test $P_i$ to the last of $k+1$ pairs
in the relative entropy data processing inequality gives
\begin{align*}
 &D_{\rm rel}(\omega_i^{\otimes(k+1)}\Vert\Sigma_{k+1})
       -D_{\rm rel}(\eta_i\Vert\Sigma_k)\\
 &\quad\ge \Tr\eta_i(\log\Sigma_k-\log A_i)
 \ge 1-\Tr\eta_i\mathcal T_{\Sigma_k}(A_i)
 =\sum_j \Tr(\eta_i M_j)L(P_i,P_j).
\end{align*}
Indeed the true state passes with certainty and the unnormalized
pass block of the reference is $A_i$. The second inequality is the
supporting tangent inequality for the operator concave logarithm.
For singular $A_i$ take the limit from $A_i+\delta\Sigma_k$,
using $A_i\ge p_i\eta_i$. The label-dependent test only enters this
proof. Summing in $k$ and averaging in $i$ bounds the Bayes risk by
$\chi_m/m$, where $\chi_m$ is the Holevo information of the ensemble
of $m$ pairs.

For the orbit under consideration, purify the reference state once
and apply $U_i^{\otimes 2m}$ on the system registers of $m$ such
purifications. Each resulting vector is a homogeneous polynomial of
degree $2m$ in the $D^2$ entries of $U_i$ with vector coefficients.
Their span has dimension at most the number of monomials. Discarding
the purifying registers cannot increase the Holevo information, so
\begin{equation}\label{eq:orbit-capacity}
 \chi_m\le\log\binom{2m+D^2-1}{2m}
 \le C D^2\log(e+m/D^2).
\end{equation}
This bound is independent of the prior. Finite-dimensional minimax,
applied to the compact convex sets of priors and $m$-pair POVMs with
the given list of outcomes, yields a single measurement with the
same worst-case risk bound.

Use a trace norm $s$-net of the orbit, retaining one realizing unitary
for each net point. Replacing the true input by a net point changes
the expectation of a fixed loss in $[0,1]$ by at most $ms/2$, by
telescoping the tensor product. The change of the loss function is
at most $s$ since $L(P,Q)=1-\Tr(\Omega Q)$. Taking
$m=\lceil C D^2h^{-2}\log(e/h)\rceil$ with $C$ large and
$s\le c h^2/m$ with $c$ small gives expected loss at most $0.01h^2$.
Markov's inequality proves the assertion.
\end{proof}

\subsection{Matching the sites}

Work on the success event of Lemma~\ref{lem:orbit-measure}. For any
traceless Hermitian unit direction $W$ on one estimated site,
$W^2=I$ and $A_W=W\otimes I+I\otimes W$ commutes with $\widehat P$.
Consequently
\[
 \norm{(I-P)A_WP}_{S_2}\le \norm{[A_W,P-\widehat P]}_{S_2}
 \le 4h\sqrt R.
\]
Write $W_j$ for the component of $W$ on true Pauli words of weight
$j$. We have the identity
\begin{equation}\label{eq:leakage}
 R^{-1}\norm{(I-P)A_WP}_{S_2}^2
 =\sum_{j=0}^N \big[2+2\cdot 3^{-j}-4(2/3)^j\big]\norm{W_j}_2^2 .
\end{equation}
In fact, $R^{-1}\Tr(PA_W^2)$ gives the first two terms by the
maximally mixed marginals and the one-site Pauli correlation
matrix $I_3/3$. The two summands of $A_W$ have identical compressions
to $P$ since the global swap acts there as the identity. On one
symmetric pair the compressions of $\sigma^\alpha\otimes I$ are
traceless, mutually orthogonal and have squared norm $2/3$ for
the normalized trace on the three-dimensional space. Tensoring gives
the subtracted term $R^{-1}\Tr((PA_WP)^2)$.

Let $\Pi$ project onto the true weight-one space, with summands
$\Pi_i$ for the sites. The weights in \eqref{eq:leakage} are at least
$4/9$ for $j\ge2$, so $\norm{W-\Pi W}_2\le a=6h$. To see why this
matches entire sites, complete $W$ to a positively oriented estimated
Pauli triple $(W,Y,Z)$ as in \cite[Lemma~17]{Hidden}. Write
$f(A,B,C)=\tau(C[A,B]/(2\mathrm i))$ and $W^\perp=W-\Pi W$,
and likewise for $Y$. Then
\begin{align*}
 1-3a^2&\le 1-\norm{W^\perp}_2^2-\norm{Y^\perp}_2^2
             +f(W^\perp,Y^\perp,Z)\\
 &= f(\Pi W,\Pi Y,Z)
 \le \sum_i \norm{\Pi_i W}_2\norm{\Pi_i Y}_2\norm{\Pi_i Z}_2
 \le \max_i\norm{\Pi_i W}_2 .
\end{align*}
The first estimate uses $\norm Z_\infty=1$ and Cauchy--Schwarz.
The equality uses cyclicity and the triple relations. The upper
bound follows from the cross product on each site.

For small enough $h$ the maximizing site is unique and hence constant
on the connected sphere of estimated directions. Two estimated sites
cannot map to the same site, since six orthonormal directions would
project to a three-dimensional space with sum of squared lengths
greater than three. On each matched pair the projection has singular
values in $[1-3a^2,1]$. Its polar isometry moves each direction by
$O(a)$ in the ambient norm $\norm{\cdot}_2$. This isometry preserves
orientation, since reversing it would change the normalized trace
of the triple product by $2$ in modulus, while replacing the three
unitaries one at a time costs $O(a)$. Thus the estimated axes
$A_{i,\alpha}$ satisfy, in a common choice of true labels and frames,
\begin{equation}\label{eq:coarse-axes}
 \max_{i,\alpha}\norm{A_{i,\alpha}-\sigma_i^\alpha}_2\le Ch .
\end{equation}
Only the proof uses this choice of true coordinates.

\subsection{Conditional tomography and operator norm refinement}

For any laboratory observable $A$, set
\[
 \mathcal C(A)=D\Tr_1((A\otimes I)\Omega).
\]
In the true coordinates this is the tensor product of the one-qubit
maps $A\mapsto(A+\Tr(A)I)/3$, by the swap formula for $P_{\rm sym}$.
It preserves the trace and the identity, contracts the operator norm
and has eigenvalue $3^{-j}$ on words of weight $j$. For a known
traceless Hermitian contraction $A$, the effect $(I+bA)/2$ on the
first register succeeds with probability $1/2$ and leaves the second
in the state
\begin{equation}\label{eq:conditioned-state}
 \rho_A=D^{-1}(I+b\mathcal C(A)).
\end{equation}
Here $b>0$ is a small absolute constant. This procedure supplies all
the access to $\mathcal C$ used below.

\begin{lemma}\label{lem:near-mixed}
For sufficiently small fixed $b>0$, a state $\rho$ with
$\norm{D\rho-I}_\infty\le b$ admits an estimate with
$D\norm{\widehat\rho-\rho}_\infty\le\epsilon$ with probability at
least $0.99$ from $O(D^2/\epsilon^2)$ copies, for $0<\epsilon\le1$.
\end{lemma}
\begin{proof}
This also follows from relative-error tomography \cite[Theorem~1.3]{Relative}.
We give a direct argument for the regime needed here. The Keyl
measurement on $n$ copies outputs a partition $\lambda$ of $n$
padded to length $D$ and a unitary $U$. Write $U_j$ for the first
$j$ columns and $a_j=\lambda_j-\lambda_{j+1}$, where
$\lambda_{D+1}=0$. By \cite[eqs.~(20), (141)]{Keyl}, the factor in the
density depending on $\rho$ is
$\prod_j\det(U_j^\dagger\rho U_j)^{a_j}$. For a positive input $B$
of arbitrary trace the total mass is $(\Tr B)^n$ by homogeneity.

For an outcome $y=(\lambda,U)$ and a candidate state $\sigma$ in the
same box as $\rho$, define
\[
 T_y(\sigma)=\frac{1}{n}\sum_j a_j P_j(\sigma),
 \qquad
 P_j(\sigma)=\text{orthogonal projection onto }
                  \operatorname{ran}(\sqrt\sigma\,U_j).
\]
Fix a unit vector $v$, and put $p_j=v^\dagger P_j(\rho)v$ and
$q=v^\dagger\rho v$. For real $s$ replace $\rho$ by
$B=\sqrt\rho\,(I+(e^s-1)vv^\dagger)\sqrt\rho$. The determinant lemma
gives the density ratio $\prod_j(1-p_j+p_je^s)^{a_j}$.
As $1-p+pe^s\ge e^{ps}$, taking expectations gives
\[
 \mathbb E_\rho \exp(ns\,v^\dagger T_y(\rho)v)
 \le (1-q+qe^s)^n .
\]
Since $q\le (1+b)/D$, the two Bernoulli Chernoff bounds at tolerance
$u/D$, followed by a $1/4$-net of the complex unit sphere, give
\[
 \Pr_\rho\{D\norm{T_y(\rho)-\rho}_\infty>2u\}
 \le 2\cdot9^{2D}e^{-cnu^2/D},\qquad 0<u\le1.
\]

To eliminate the unknown input from the estimator, note that
the projections are nested with ranks $j$, so the eigenvalues
of $T_y(\rho)$ are $\lambda_j/n$. On the good event,
$(\lambda_1-\lambda_D)/n\le 2(b+2u)/D$. Also,
\[
 \norm{P_j(\sigma)-P_j(\rho)}_\infty
 \le CD\norm{\sigma-\rho}_\infty .
\]
Indeed $X=\sqrt\sigma-\sqrt\rho$ solves
$\sqrt\sigma X+X\sqrt\rho=\sigma-\rho$. Its integral solution
$\int_0^\infty e^{-s\sqrt\sigma}(\sigma-\rho)e^{-s\sqrt\rho}\,ds$
gives $\norm X_\infty\le C\sqrt D\norm{\sigma-\rho}_\infty$.
For either subspace, the distance of its unit vectors to the other
is at most $\norm X_\infty/\sqrt{(1-b)/D}$ by the smallest singular
value bound on both column matrices. This proves the asserted
projection estimate. Since $P_D(\sigma)=I$, summing only for $j<D$
gives
\[
 \norm{T_y(\sigma)-T_y(\rho)}_\infty
 \le C(b+2u)\norm{\sigma-\rho}_\infty .
\]
Choose $b$ small and $u=c'\epsilon$ with $c'$ small enough that
the coefficient is at most $1/2$ and $8u\le\epsilon$.
Minimize $\norm{\sigma-T_y(\sigma)}_\infty$ over the compact box
of states. The true state has residual at most $2u/D$.
The triangle inequality therefore gives
$D\norm{\widehat\rho-\rho}_\infty\le8u$ for any minimizer.
Taking $n\ge C D^2/\epsilon^2$ proves the probability bound.
\end{proof}

It follows from \eqref{eq:conditioned-state} that
$O(D^2\eta^{-2}\log(2/\delta))$ pairs suffice to estimate
$\mathcal C(A)$ by a traceless Hermitian matrix to operator norm
error $\eta$ with failure probability $\delta$. Indeed, use a fixed
multiple of the required number of successful trials and count a
shortfall as failure. A binomial tail bound makes this probability
less than $0.01$. In independent repetitions at precision $\eta/3$,
choose an estimate with a strict majority of neighbours within
$2\eta/3$ of it. If a strict majority are accurate, such a choice
exists and lies within $\eta$ of the truth. Fresh inputs allow the
same bound conditional on any previous measurement history.

For a coarse axis $A$ in \eqref{eq:coarse-axes}, Cauchy--Schwarz on
the Pauli coefficients yields
\begin{align*}
 \norm{(3\mathcal C)^kA-\Pi A}_\infty
 &\le 3^k\bigg(\sum_{j=2}^N\binom Nj 3^{j-2kj}\bigg)^{1/2}
        \norm{A-\Pi A}_2
 \le C N3^{-k} h ,
\end{align*}
where the second inequality uses $3^k\ge 3\sqrt N$ and the
binomial remainder. Moreover
$\norm{\Pi A-\sigma_i^\alpha}_\infty\le C\sqrt{3N}\,h$ by counting
weight-one words. For a desired accuracy $\zeta\in(0,1/10)$ set
\begin{equation}\label{eq:axis-budget}
 h=c\zeta/\sqrt N,\quad k=\lceil\log_3(3\sqrt N)\rceil,\quad
 \eta=c\zeta/(k3^k).
\end{equation}
The small initial tail $\norm{A-\Pi A}_2\le6h$ allows $k$ to be
chosen independently of $\zeta$.

Start at $D_0=A$. At each step abort if $\norm{D_l}_\infty>2$.
Otherwise estimate $\mathcal C(D_l/2)$ to error $\eta/2$, and double
the estimate to obtain $D_{l+1}$. On successful calls contractivity
gives $\norm{D_l-\mathcal C^l(A)}_\infty\le l\eta$, so no abort occurs.
Thus $3^kD_k$ has accumulated error at most $3^k k\eta$. Taking $c$
small gives total error at most $\zeta$ from the matched true axis.
Allocate failure probability $1/(300Nk)$ to each of the $3Nk$ calls.
Finally minimize the largest operator norm discrepancy from the
refined matrices over all exact Pauli frames obtained by conjugating
the standard frame with one unitary. Compactness and feasibility of
the true frame give exact estimated axes within $2\zeta$ of their
matched true counterparts.

\subsection{Local inversion and propagation}

We record two estimates that also apply to interactions of higher
fixed weight. Let $(P_a)$ be distinct nonidentity Pauli words of
bounded weight, with a bounded number of words at each site. Use a
bounded-degree graph containing every pair of sites in a common
word as an edge. For a site $o$ and fixed $\mu\ge0$ set
\[
 d_a=\operatorname{dist}(o,\operatorname{supp} P_a),\qquad
 \norm{v}_{o,\mu}=\max_a e^{-\mu d_a}|v_a|.
\]
At $\mu=0$ use the full maximum norm. For $\mu>0$ omit components
disconnected from $o$, which factor out of the relevant expectations.
The same weights can be defined by distance to a nonempty set of
sites in place of $o$.

\begin{lemma}\label{lem:thermal-inverse}
Let $\mathcal F(w)_a=\Tr(P_a e^{-\sum_b w_bP_b})/
\Tr(e^{-\sum_b w_bP_b})$. For
$\norm{w}_\infty,\norm{w'}_\infty\le u$ with $u>0$ sufficiently small
in terms of $\mu$ and the locality bounds,
\[
 \norm{\mathcal F(w)-\mathcal F(w')+(w-w')}_{o,\mu}
 \le \tfrac12\norm{w-w'}_{o,\mu},\qquad
 \norm{w-w'}_{o,\mu}\le 2\norm{\mathcal F(w)-\mathcal F(w')}_{o,\mu}.
\]
\end{lemma}
\begin{proof}
The unweighted estimate follows by integration from
\cite[Lemma~4.3]{HKT}. For the weighted version, use the expansion
of \cite[Theorem~3.1 and eqs.~(96)--(99)]{HKT}, absorbing the inverse
temperature into $w$. The linear term in row $a$ is $-w_a$.
Each homogeneous polynomial of degree $k$ in that row has sum of
absolute coefficients at most $C^k$ and only involves words within
$k$ steps of $a$ in the graph of overlapping supports. This graph
has bounded degree. Two overlapping supports have distances from
$o$ differing by at most one. Thus each variable $w_b$ in the
polynomial satisfies $d_b-d_a\le k$. Telescoping each monomial
bounds the weighted remainder difference by
\[
 \norm{w-w'}_{o,\mu}\sum_{k\ge2}k C^k u^{k-1}e^{\mu k}.
\]
Choose $u$ so this series is at most $1/2$. The other inequality
follows by subtraction.
\end{proof}

We use a finite-time form of the Lieb--Robinson argument
\cite{NS}. We include the proof to track both coefficient errors
and errors in the recovered frame.

\begin{lemma}\label{lem:local-motion}
Let $H=\sum_a H_aP_a$, $K=\sum_a K_aP_a$ have uniformly bounded
coefficients on such a list, with zero padding as needed. For a
unitary $F$ put $w=\max_{i,\alpha}\norm{[F,\sigma_i^\alpha]}_\infty$.
For an effect $E$ on site $o$ write $E_H(z)=e^{\mathrm izH}Ee^{-\mathrm izH}$.
For $|z|\le T$,
\[
 \norm{E_{FKF^\dagger}(z)-E_H(z)}_\infty
 \le C_{T,\mu}\big(w+\norm{(K_a-H_a)_a}_{o,\mu}\big).
\]
If the coefficient errors for words touching the ball $B_{r-1}(o)$
are bounded by $\delta$, $r\ge1$, the right side can be replaced by
$C_T(w+\delta+(C|z|)^r/r!)$.
\end{lemma}
\begin{proof}
Set $l_i(z)=\max_\alpha\norm{[\sigma_i^\alpha,E_K(z)]}_\infty$.
For $z\ge0$, differentiating the commutator and integrating its
isometric homogeneous evolution gives
\[
 l_i(z)\le 2\mathbf 1_{\{i=o\}}+
 C\int_0^z\sum_{j\in\{i\}\cup\{j:j\sim i\}} l_j(v)\,dv.
\]
Indeed $[\sigma_i^\alpha,K]$ is a bounded sum of Pauli words on
the indicated neighbourhood and one expands the commutator of each
product. For negative times replace $K$ by $-K$. Iteration gives
$l_i(z)\le 2(e^{C|z|(I+A)})_{io}$ for the adjacency matrix $A$.
If the graph has maximum degree $\Delta$, the $k$th power of $I+A$
has column sums at most $(1+\Delta)^k$ and reaches only sites within
distance $k$. Therefore, with $s_i=\operatorname{dist}(o,i)$,
\[
 \sum_i e^{\mu s_i}l_i(z)\le C_{T,\mu},\qquad
 \sum_{s_i\ge r}l_i(z)\le C_T(C|z|)^r/r!,
\]
where we omit components disconnected from $o$. Duhamel's formula gives
\[
 \norm{E_K(z)-E_H(z)}_\infty\le
 \int_0^{|z|}\sum_a|K_a-H_a|\sum_{i\in\supp P_a}
 l_i(\operatorname{sgn}(z)v)\,dv .
\]
For the first bound use $d_a\le s_i$ in each summand. For the second
split at distance $r$ and use the uniform coefficient bound beyond it.
This proves both claims for $F=I$.

For an operator $L$ supported on $S$, average $F$ over the four
Pauli conjugations at each site in $S$. The average commutes with
$L$, and each averaging step changes the operator by at most $w$.
Hence $\norm{[F,L]}_\infty\le2w|S|\norm L_\infty$. Now average
$E_K(z)$ outside $B_j(o)$ to obtain $L_j$. Successively removing
the shell at distance $j$ gives
$\norm{L_j-L_{j-1}}_\infty\le\sum_{s_i=j}l_i(z)$ for $j\ge1$.
As $|B_j(o)|\le(1+\Delta)^j$, applying the preceding commutator
bound to $L_0$ and these differences gives
$\norm{[F,E_K(z)]}_\infty\le C_T w$ by the weighted estimate at
$\mu=\log(1+\Delta)$. Conjugation of the initial effect costs at most
$2w$. Combining these bounds proves the lemma.
\end{proof}

\subsection{Recovering the generator and counting the copies}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:general}]
In each Gibbs setting, measure all one- and two-site Pauli words
in the final estimated frame, using a fresh batch for each word.
Hoeffding's inequality and a union bound give simultaneous error
at most $\zeta$ with failure probability at most $0.03$ using
$O(N^2\zeta^{-2}\log(2N))$ copies. The discrepancy between each
estimated and matched true word costs at most $4\zeta$ in operator
norm, uniformly over the state used for the expectation.

For each setting fit a vector of coefficients in the Gibbs exponent
with the convention $\rho\propto e^{-\sum_a w_aP_a}$. Minimize the
largest residual over all measured words, allowing all graphs of
degree at most $d$ and coefficients of magnitude at most $C_1t$.
Here $C_1$ is a fixed upper bound after rescaling by $t$, chosen
to include the true vectors. The minimization is compact. The
predicted means in an exact frame depend only on the coefficients
in that frame. Thus the true vector has residual at most $5\zeta$.
Compare each fit with the truth on their union graph, of degree at
most $2d$. Restricting the residual bound to the words on this graph
allows Lemma~\ref{lem:thermal-inverse} at $\mu=0$ for sufficiently
small $t_0$. We obtain estimates of the coefficients of
$A_0=\beta_0H$ and $A_1=\beta_1(H+V)$ to maximum error $O(\zeta)$.

Use the largest estimated two-site coefficient of $A_0$ in absolute
value. Its magnitude is at least $ct$ by the strong edge assumption,
provided $\zeta/t$ is sufficiently small. The ratio of the corresponding
estimates in $A_1$ and $A_0$ estimates $q=\beta_1/\beta_0$ to
$O(\zeta/t)$. Hence the estimated coefficients in $A_1-qA_0$
differ from those of $\beta_1V$ by $O(\zeta)$, since the coefficients
of $A_0$ are $O(t)$. Keep only the largest one-site block in Euclidean
norm. It is the correct block because
$\norm{V}_2\ge|\tau(BV)|\ge\ell_*$. Written in the estimated frame,
the resulting operator $L$ obeys
$\norm{L-\beta_1V}_\infty\le C\zeta$.
Consequently $\tau(BL)/\ell$ estimates $\beta_1$ to $O(\zeta)$,
and dividing by the estimated ratio gives the same accuracy for
$\beta_0$. The procedure may return an arbitrary answer whenever a
required denominator is too small, an event excluded on success.

After division by the estimated $\beta_0$, let $K$ denote the fitted
generator in the matched true frame. Its maximum coefficient error is
$O(\zeta/t)$. The actual output is $\widehat H=FKF^\dagger$ with
$F$ the unitary carrying the true frame to the estimated one, so
$\max_{i,\alpha}\norm{[F,\sigma_i^\alpha]}_\infty\le2\zeta$.
Lemma~\ref{lem:local-motion} at $\mu=0$ gives simultaneous probability
error $O_T(\zeta/t)$ for all states, true one-site effects and allowed
times. Taking $\zeta=c_T\gamma t$ suffices. Alternatively, summing
over $O(N)$ nonzero terms yields
$\norm{\widehat H-H}_\infty\le CN\zeta/t$.
Taking $\zeta=c\gamma t/[N(1+T)]$ then gives operator norm accuracy
and, by Duhamel's formula, probability error at most $\gamma$ even
for arbitrary effects.

The failure probabilities sum to less than $1/3$. Including rejected
pairs and charging two systems per pair, the total budget is at most
\begin{equation}\label{eq:total-upper}
 C\left[2D^2 h^{-2}\log(e/h)+2NkD^2\eta^{-2}\log(2Nk)
             +N^2\zeta^{-2}\log(2N)\right].
\end{equation}
With \eqref{eq:axis-budget}, this is at most
\[
 C D^2N^2\zeta^{-2}\left[\log^4(2N)
                    +N^{-1}\log(e\sqrt N/\zeta)\right].
\]
The collective measurement and minimizations give a sample bound
without an efficiency guarantee for their implementation.
\end{proof}
\section{How much information can the static sources supply?}\label{sec:lower}

We prove both lower bounds in Theorem~\ref{thm:general} on the orbit
of any one admissible model. Only the embedding varies. The learner
may know all the hidden coefficients, both inverse temperatures and
the laboratory matrix of the control $V$. We will even use a common
laboratory effect and a common positive prediction time. The input
states of the prediction queries will vary.

\subsection{A large subspace of small thermal weight}

Fix the reference model and work in its hidden coordinates. Write
$K_s=H+sV$ and $\mathcal Z_s=\Tr e^{-\beta_s K_s}$. Let $a$ be the
control site and $ij$ a strong edge, oriented so that $i\ne a$.
We allow $j=a$. Put $A=\{a,i,j\}$ and $d_A=2^{|A|}\le 8$.

\begin{lemma}\label{lem:common-band}
There is a projection $Q=I_A\otimes Q_*$ with $\tau Q\ge 3/4$
such that, for both $s=0,1$,
\begin{equation}\label{eq:band-bounds}
 \norm{K_s Q}_\infty\le C\sqrt{S_0},
 \qquad
 \norm{(\rho_s-\mathcal Z_s^{-1} I)Q}_\infty
       \le \frac{C\sqrt{x}}{D}e^{-cx}.
\end{equation}
\end{lemma}

\begin{proof}
First we show that $\mathcal Z_s\ge cD e^{cx}$. Expand $K_s$
in nonidentity Pauli words, combining coefficients of equal words.
Partition the one-site words into classes whose sites are distinct
and pairwise nonadjacent, and the two-site words into separate
classes with pairwise disjoint supports. Greedy coloring suffices
with a number of classes bounded in terms of $d$, since each site
meets at most $3+9d$ words. Choose a class $\mathcal F$ capturing
at least a constant fraction of the sum of squared coefficients
$\tau K_s^2$, and denote the selected coefficients by $h_P$.

The commuting words in $\mathcal F$ have independent uniform signs
under the normalized trace, by disjointness of their supports. On
each joint eigenspace with signs $(u_P)$, the mean of $K_s$ equals
$\sum_{P\in\mathcal F}h_Pu_P$. Indeed, expanding the joint projection
$\prod_{P\in\mathcal F}(I+u_P P)/2$ gives no other word appearing in
$K_s$. A product of two selected one-site words lies on a nonedge,
and a product of two or more selected edge words has weight at least
four. Scalar Jensen applied to the spectral distribution of $K_s$
in the normalized state of each eigenspace gives
\[
 \frac{\mathcal Z_s}{D}
 \ge \prod_{P\in\mathcal F}\cosh(\beta_s h_P)
 \ge \exp(c\beta_s^2\tau K_s^2).
\]
The second inequality uses bounded coefficients and bounded
$\beta_s$. Since $\tau K_s^2\ge S_0/2-\norm{V}_2^2$, this proves the
claim after a change of constants.

Let $F_s$ be the spectral projection of $|K_s|$ above
$K\sqrt{S_0}$. We have $\tau F_s\le C/K^2$ since
$\tau K_s^2\le C S_0$. For each basis vector of each range
$\operatorname{ran}F_s$, take its $d_A$ partial inner products
against an orthonormal basis on $A$. Let $Q_*$ project onto the
orthogonal complement of the span of all these vectors on $A^c$.
Then
\[
 Q\le I-F_s\quad(s=0,1),\qquad
 \tau(I-Q)\le d_A^2\sum_{s=0}^1\tau F_s\le 1/4
\]
for a sufficiently large fixed $K$. Range inclusion gives the first
inequality of \eqref{eq:band-bounds}. For the second, on either
retained spectral interval we have
$|e^{-\beta_s u}-1|\le C\sqrt x\,e^{C\sqrt{x}}$.
Divide by $\mathcal Z_s$ and absorb $e^{C\sqrt{x}}$ by decreasing
the exponential rate. This argument requires no commutation
between $Q$ and $K_s$.
\end{proof}

\subsection{Embedding many distinguishable dynamics}

We construct projections $P_1,\dots,P_L$ on $A^c$, supported in
$Q_*$, with
\begin{equation}\label{eq:lower-pack}
 \log L\ge cD^2,\qquad
 \tau|P_k-P_l|\ge c \quad (k\ne l).
\end{equation}
Here and below we extend operators on $A^c$ by the identity on $A$
when using the full normalized trace. Choose a $2r$-dimensional
subspace of $\operatorname{ran} Q_*$ with $r\ge cD$ and split it into
two equal blocks. Consider real $r\times r$ matrices $R$ with
independent uniform entries $\pm1/\sqrt r$. For real unit vectors
$v,w$, the tail of $|v^{\mathsf T}Rw|$ at $u$ is at most
$2e^{-ru^2/2}$. A $1/4$-net of size at most $9^r$ for each vector
therefore shows that at least half of the matrices have
$\norm{R}_\infty\le C$. Greedily select from this half and discard
each Hamming ball of radius $r^2/4$ around the selected matrix.
Each ball contains at most $2^{r^2}e^{-cr^2}$ matrices by the
binomial tail bound. We obtain at least $e^{cr^2}$ matrices with
pairwise squared Frobenius distances at least $r$.

For each selected matrix take the orthogonal projection $P_R$ onto
its graph $\{(v,Rv):v\in\mathbb C^r\}$, extended by zero on the
remaining subspace of $A^c$. For two such matrices $R,S$, the
isometries onto the graph of $R$ and the orthogonal complement of
the graph of $S$ in the two blocks are
$\binom{I}{R}(I+R^\dagger R)^{-1/2}$ and
$\binom{-S^\dagger}{I}(I+SS^\dagger)^{-1/2}$. Hence on $A^c$,
\[
 \norm{P_R-P_S}_{S_2}^2
 =2\norm{(I+SS^\dagger)^{-1/2}(R-S)(I+R^\dagger R)^{-1/2}}_{S_2}^2
 \ge c r .
\]
The singular values of a difference of projections are at most one.
Thus its trace norm is at least $cr$, proving \eqref{eq:lower-pack}.

Choose oriented Pauli axes on $i$ and $j$ so that the column of
the interaction on $ij$ corresponding to $\sigma_j^z$ is
$\lambda\sigma_i^z$, where $\lambda$ is the largest singular value
of $J_{ij}$. This is possible by choosing a right singular direction
at $j$ and its normalized image at $i$. In particular,
$\lambda\ge j_*/\sqrt 3$. Fix $\theta=1/4$ and put
\[
 E=(I+\sigma_i^x)/2,\qquad
 W_k=\exp(i\theta\sigma_i^x P_k),\qquad H_k=W_kHW_k^\dagger .
\]
Conjugate the reference embedding by $W_k$. As $W_k$ commutes
with $V$ and $E$, the calibration is unchanged and $E$ is a common
one-site effect in all the embeddings. For $k\ne l$ set
\[
 G_{kl}=\operatorname{sgn}(P_k-P_l),\qquad
 \xi_{kl}=D^{-1}(I+\sigma_i^z\sigma_j^z G_{kl}).
\]
These are valid laboratory states with $\norm{D\xi_{kl}}_\infty\le 2$,
since $G_{kl}$ is a Hermitian contraction on $A^c$ and the Pauli
factor is traceless.

Write $p_k(\xi,z)=\Tr(\xi e^{izH_k} E e^{-izH_k})$. The derivative
at zero is the mean of $W_k i[H,E]W_k^\dagger$. In the trace
pairing with $\sigma_i^z\sigma_j^zG_{kl}$ only the term
$-\lambda\sigma_i^y\sigma_j^z$ of $i[H,E]$ contributes, since $W_k$
acts trivially at $j$. Conjugation by $W_k$ sends $\sigma_i^y$ to
\[
 \sigma_i^y(I-P_k)+
 (\cos(2\theta)\sigma_i^y-\sin(2\theta)\sigma_i^z)P_k.
\]
Consequently
\[
 |\partial_z p_k(\xi_{kl},0)-\partial_z p_l(\xi_{kl},0)|
   =\lambda\sin(2\theta)\tau|P_k-P_l|\ge c .
\]
This computation only pairs $G_{kl}$ with the difference of the
projections. The individual projections need not commute.
The second derivative in either model is bounded in absolute value
by $\norm{[H,[H,E]]}_\infty\le C$. Indeed, only terms touching $i$
enter the first commutator, and the second commutator involves only
terms meeting $i$ or its neighbors. Conjugation preserves this bound
because $W_k$ fixes $E$. Taylor's theorem gives a common
$z_0\in(0,T]$ at which all the pairwise probability gaps on their
respective witnesses are at least $c_T>0$. For the pure-state task,
some pure component of each $\xi_{kl}$ retains at least this gap
by linearity.

For $\gamma<c_T/3$, a uniformly accurate predictor decodes the
model label. Evaluate it on the finite list of witnesses at $z_0$
and retain each candidate agreeing within $\gamma$ on the entire
list. On the success event precisely the true label survives. This
step uses simultaneous accuracy across queries.

\subsection{Information bounds for the two experiments}

For $W=W_k$ set $Y=W-I$. Then $Y=QYQ$, $\norm{Y}_\infty\le 2$,
and normality of $Y$ implies $\Tr Y^\dagger[K_s,Y]=0$. Using
$[\rho_s,K_s]=0$ and the Gibbs logarithm, we obtain
\begin{align}
 D_{\rm rel}(W\rho_sW^\dagger\Vert\rho_s)
 &=\beta_s\Tr\big(\rho_s W^\dagger[K_s,W]\big)\notag\\
 &=\beta_s\Tr\big((\rho_s-\mathcal Z_s^{-1}I)Y^\dagger[K_s,Y]\big)
       \notag\\
 &\le C\beta_s D\norm{(\rho_s-\mathcal Z_s^{-1}I)Q}_\infty
                  \norm{K_s Q}_\infty
 \le Cx e^{-cx}.\label{eq:lower-gibbs}
\end{align}
Here $\norm{[K_s,Y]}_\infty\le 4\norm{K_s Q}_\infty$ and the last
step uses Lemma~\ref{lem:common-band}. The scalar subtraction in the
second line supplies a factor of $\sqrt{x}$ at small $x$.

Give the label the uniform distribution. An algorithm with budget
$n$ can be simulated by supplying in advance $n$ independent copies
from each available source, counting a pair as one source output in
this enlarged experiment. Classical requests can be served from the
corresponding registers while retaining arbitrary quantum memory.
All subsequent processing is independent of the unknown label.
By the Holevo bound and Fano's inequality~\cite{Wilde}, decoding
with error at most $1/3$ requires the input Holevo information to be
at least $(2/3)\log L-\log 2\ge cD^2$.

For the two Gibbs sources together, the Holevo information is at
most the mean relative entropy to
$\rho_0^{\otimes n}\otimes\rho_1^{\otimes n}$ of the reference
model. Indeed this mean exceeds the Holevo information by the
relative entropy of the average state to that same reference.
Additivity and \eqref{eq:lower-gibbs} thus give
$cD^2\le Cnx e^{-cx}$ in the thermal experiment.

In the augmented experiment the two collections, thermal and paired,
are independent given the label. Entropy subadditivity bounds their
joint Holevo information by the sum for the two collections.
For the entire paired collection, purify the reference state
$\Omega^{\otimes n}$ and apply $W_k^{\otimes 2n}$ to the system
registers alone. The resulting vectors are homogeneous polynomials
of degree $2n$ in the $D^2$ entries of $W_k$, with vector-valued
coefficients. Their span has dimension at most the number of
monomials. The entropy of their mixture is bounded by the logarithm
of this dimension, and discarding the purification registers cannot
increase Holevo information. Hence
\[
 cD^2\le Cnx e^{-cx}+\log\binom{2n+D^2-1}{2n}
 \le C'n+2n\log\left(e\left(1+\frac{D^2}{2n}\right)\right).
\]
Upon division by $D^2$, the right side tends to zero as
$n/D^2\downarrow0$. Thus $n\ge c'D^2$, completing the proof of
Theorem~\ref{thm:general}.
\section{A transverse field on every site}\label{sec:transverse}

We prove Theorem~\ref{thm:chain}. Write $\rho=e^{-\beta K_s}/\Tr e^{-\beta K_s}$
before embedding and $\rho^W=W\rho W^\dagger$ in the laboratory.
Write $x=(x_1,\ldots,x_N)$, $x_j=\pm1$, for a basis string, $x^j$
for its flip at $j$, and $p(x)=\langle x|\rho|x\rangle$. Estimates
are uniform in the setting, couplings and chain length. Write
$\Pr_\beta$ for $p$ and $\Pr_{\rm u}$ for the fair product law.
On wires $3,\ldots,N$ the $Z$ measurement has the same law before
and after embedding.

\subsection{A local comparison of diagonal and off-diagonal entries}

Expanding the full Gibbs density can incur an error growing with volume.
We expand only the imaginary-time evolution of a local operator.

\begin{lemma}\label{lem:flip}
Let $D_s(x)=\langle x|K_s|x\rangle$. For sufficiently small $\beta>0$,
\begin{align}
 \frac{p(x^j)}{p(x)}
 &=1-\beta\big(D_s(x^j)-D_s(x)\big)+O(\beta^2),\label{eq:flip}\\
 |\langle x|\rho|x^j\rangle|&\le C\beta\sqrt{p(x)p(x^j)} .\label{eq:off}
\end{align}
In particular, uniformly in the other signs,
\begin{align}
 \tfrac12-C\beta\ \le\ \Pr_\beta(x_j=1\mid x_{\ne j})\
 &\le\ \tfrac12-c\beta\qquad (j\ge3),\label{eq:conditional}\\
 \mathbb E_\beta(x_1 x_2\mid x_{\ne1})&=-\beta J+O(\beta^2).
 \label{eq:amplitude}
\end{align}
\end{lemma}
\begin{proof}
For $A$ of bounded support the nested commutator $\ad_{K_s}^k(A)$
has norm at most $C^k k!\norm{A}_\infty$, with $\ad_K(A)=[K,A]$.
In each summand after $l$ brackets the support has grown by at most
$l$ sites, so at most $C(l+1)$ terms can enter the next bracket.
For a single-site Pauli $U$ put $R=e^{-\beta K_s/2} U e^{\beta K_s/2}$.
The series gives, in operator norm,
\[
 R^\dagger R
 =\rho^{-1/2} U\rho U\rho^{-1/2}
 = I-\beta(UK_sU-K_s)+O(\beta^2).
\]
For $U=X_j$ the difference $\Delta=UK_sU-K_s$ is diagonal and
supported on at most three sites. The same series gives
$\norm{\Delta-\rho^{1/2}\Delta\rho^{-1/2}}_\infty\le C\beta$.
Consequently $v=\rho^{1/2}|x\rangle/\sqrt{p(x)}$ satisfies
$\norm{(\Delta-\Delta(x))v}\le C\beta$, where $\Delta(x)$ denotes
the diagonal entry. Taking the expectation of $R^\dagger R$ in $v$
proves \eqref{eq:flip}. For $U=Z_j$ we have
$\norm{R^\dagger R-I}_\infty\le C\beta$. The $(x,x^j)$ entry of
$U\rho U-\rho$ is $-2\langle x|\rho|x^j\rangle$. Sandwiching
$R^\dagger R-I$ between the corresponding columns of $\rho^{1/2}$
proves \eqref{eq:off}.

At a control wire $j\ge3$ the diagonal field conditioned on the
other signs lies between $1-2/4$ and $2+2/4$. At wire 1 it is $Jx_2$.
Normalizing the two weights in \eqref{eq:flip} gives
\eqref{eq:conditional} and \eqref{eq:amplitude}.
\end{proof}

Put $A_-=\{M_z\le-\sqrt m\}$ and $A_+=\{M_z\ge\sqrt m\}$. We use
events also for their diagonal projections. We claim
\begin{align}
 \Pr_\beta(A_-)&\ge c,\qquad
 \Pr_\beta(A_+)\ge c e^{-C m\beta^2},\label{eq:plateaus}\\
 \Pr_\beta(M_z\ge-\sqrt m-2)&\le C e^{-c m\beta^2}.\label{eq:rare}
\end{align}
Indeed \eqref{eq:conditional} survives averaging over any subset of
the other signs. Sampling successively with independent uniform
random numbers sandwiches the control signs between two product laws
with plus probabilities $1/2-C\beta$ and $1/2-c\beta$, respectively.
Under the fair law each plateau has probability bounded below by the
central limit theorem. The upper dominating law and Hoeffding's
inequality give \eqref{eq:rare} when $\beta\sqrt m$ is larger than a
constant. Enlarging $C$ covers the remaining range.
For the increasing event $A_+$ use the lower product law $\nu$.
If $\mu$ is the fair product law then
\[
 \mu(A_+)^2\le \nu(A_+)\,\mathbb E_\nu (d\mu/d\nu)^2
 =\nu(A_+)(1-4C^2\beta^2)^{-m}.
\]
This proves \eqref{eq:plateaus} after reducing $t_0$. No classical
independence of the thermal signs was assumed.

\subsection{Reading the angles}

Let $a=\phi+\theta F$. Since $\rho$ is real in the computational
basis, a $Y_1Z_2$ expectation conditioned on any control string is
zero before rotation. On either plateau the laboratory vector obeys
\begin{equation}\label{eq:bloch}
 -\mathbb E_{\rho^W}\big[(Z_1Z_2,Y_1Z_2)\mid A_\pm\big]
 =r_\pm(\cos(2a_\pm),\sin(2a_\pm)),\qquad
 r_\pm=\beta J+O(\beta^2),
\end{equation}
where $a_-=\phi$, $a_+=\phi+\theta$. This follows from
\eqref{eq:amplitude} and $W Z_1 W^\dagger=Z_1\cos(2a)+Y_1\sin(2a)$.
Read the two vector entries on disjoint groups of copies from
the same setting at the same inverse temperature. Project the
empirical direction onto the indicated angular interval. To attain
angular error $\eta$ with fixed high probability it suffices to see
$C/(\eta^2 t^2)$ hits of the plateau in each group. A fixed budget
larger by a constant times the reciprocal of its probability suffices
by the binomial tail bound and Hoeffding's inequality. The lower
plateau thus gives $\phi$ at cost $O(\eta^{-2}t^{-2})$.
Thermal data alone can also supply $\theta$ at total cost
$O(\eta^{-2}t^{-2}e^{CNt^2})$.

With pairs we can estimate $\theta$ directly. Measure all control
wires in $Z$ on both registers, giving $F_1,F_2$, and measure
$Y$ on the first target and $Z$ on the second, giving signs $y,z$.
The control signs are independent between wires. At each wire they are fair with correlation $1/3$ between registers. Conditioning on
them rotates the two targets of $P_{\rm sym}/3$ by their respective
angles. Its Pauli correlation matrix is $I_3/3$, so for $d_F=F_1-F_2$
we have
\begin{equation}\label{eq:pair}
 \mathbb E[yz\mid F_1,F_2]=\tfrac13\sin(2\theta d_F),\qquad
 \mathbb E[3d_F yz]=G(\theta):=\mathbb E[d_F\sin(2\theta d_F)] .
\end{equation}
In the Walsh basis of the fair cube the conditional expectation from
one string to the other multiplies a character on $k$ wires by
$3^{-k}$. Hence
$\mathbb E d_F^2\ge(4/3)\operatorname{Var}_{\rm u}(F)\ge c$,
where the last bound uses both fair plateaus. Since $|d_F|\le1$,
$G'(\theta)\ge\sqrt2\,\mathbb E d_F^2$. The function $G$ is known
from the control law, or can be computed by convolving the joint
two-sign distribution $m$ times. Inverting the clipped empirical mean
in \eqref{eq:pair} costs $O(\eta^{-2})$ pairs. The common angle
$\phi$ cancels. This measurement uses no entangling gates between
registers.

\subsection{Simultaneous readout with single-qubit measurements}

Clip the angle estimates to the model intervals and condition on
their being accurate to within $\eta$. Use independent copies for
the remaining data. For each setting all measurement groups for
a moment vector use the same stable batch, including the two
groups for the first bond. The measurement bases can be chosen
before any estimation. To learn the parameters
we need the pre-embedding means of the Pauli terms of \eqref{eq:chain}
in each setting. The terms diagonal on wires $2,\ldots,N$ alone and
the terms $X_1,X_2$ commute with $W$. For the first bond, writing
$\widehat a=\widehat\phi+\widehat\theta F$, use the sum of two
sample means, one for each term of
\[
  \cos(2\widehat a)Z_1 Z_2+\sin(2\widehat a)Y_1 Z_2 .
\]
At the true angles this is exactly $WZ_1Z_2W^\dagger$.
By \eqref{eq:amplitude} and reality, conditional on each control
string the laboratory two-vector has length at most $C\beta$.
The systematic error is therefore at most $C\beta\eta$.

For $j\ge3$ let $F^j(x)=F(x^j)$ and $d_j=F-F^j$. Although $d_j$
changes sign at a flip, $\cos(\theta d_j)$ depends only on the
other signs. For any real diagonal $g$ depending only on those
other control signs,
\begin{equation}\label{eq:cosine}
 \Tr(\rho^W X_j g)=\Tr\big(\rho X_j g\cos(\theta d_j)\big).
\end{equation}
In the two blocks connected by $X_j$, conjugation inserts the
relative rotation on wire 1. Its sine term is purely imaginary
and has zero trace pairing with the real symmetric $\rho$.
In particular we can read the hidden $\Tr(\rho X_j)$ by weighting
the laboratory $X_j$ outcome by $\sec(\theta d_j)$. The other signs
determine $|d_j|$ by evaluating $F$ for both possible values of $x_j$.
The weight is even, so no measurement of $Z_j$ is needed.

Reading these weighted means separately would lose a factor of $m$.
Instead measure all bare $X_j$ simultaneously on one copy. On a
second copy choose $k$ uniformly in $\{3,\ldots,N\}$, measure $X_k$
and measure the other control signs in $Z$. Add to coordinate $j$
of the first observation the correction
\[
 \one_{\{k=j\}}m\big(\sec(\widehat\theta d_k)-1\big)
                  \,(\text{outcome of } X_k).
\]
Every coordinate is bounded by an absolute constant since
$|d_k|\le m^{-1/2}$. At the true angle the mean is exact by
\eqref{eq:cosine}. For the estimated angle the error in the cosine
ratio is at most $C\eta/m$. For any real diagonal $g$ invariant under
flip $j$, \eqref{eq:off} and the arithmetic-geometric mean inequality
give
\begin{equation}\label{eq:weighted-off}
 |\Tr(\rho X_j g)|\le C\beta\mathbb E_\beta |g|.
\end{equation}
Thus the bias of every corrected coordinate is at most $C\beta\eta/m$.
A constant number of copies per round provides a bounded random vector
for all required means, with maximum bias $O(t\eta)$.

\paragraph{Inversion for the two prediction tasks.}
For uniform prediction take the maximum norm of the moment errors.
For a fixed query take the weighted norm of
Lemma~\ref{lem:thermal-inverse} with $o=1,\ \mu=1$.
In the former case $C(t\eta)^{-2}\log N$ rounds suffice by Hoeffding's
inequality. In the latter, after $n$ independent rounds the expected
weighted norm of the centered errors is bounded by
\[
 \sum_a e^{-\operatorname{dist}(1,\supp P_a)}
 \mathbb E|\widehat m_a-\mathbb E\widehat m_a|
 \le C/\sqrt n ,
\]
since the chain has a bounded number of terms at each distance.
Thus $C(t\eta)^{-2}$ rounds suffice by Markov's inequality.
These bounds are conditional on the angle estimates. Here $\widehat
m_a$ denotes the sample mean for the term $P_a$.

In either norm fit the two exponent vectors on the known list by
minimizing the moment residual over a box of width $O(t)$ containing
the truth. Lemma~\ref{lem:thermal-inverse} gives errors $O(t\eta)$.
In the weighted norm the first bond has weight one and $Z_2$
has weight $e^{-1}$. The ratio of the two first-bond coefficients estimates
$q=\beta_1/\beta_0$ to $O(\eta)$ since $J\ge1$.
Subtracting $q$ times the baseline $Z_2$ coefficient from the second
one gives $\beta_1$. Thus both temperatures are recovered to relative
error $O(\eta)$, and the coefficients of $H$ to $O(\eta)$ in the
chosen norm. Estimates may be clipped to their allowed intervals.
With $F$ in Lemma~\ref{lem:local-motion} taken to be the identity,
that lemma gives probability error $O_T(\eta)$ in the true frame.
Indeed the fixed effect is on site 1 in that frame. For the laboratory
comparison, replacing $W$ by $\widehat W$ in both outer conjugations
and in the pulled-back effect costs at most
$4\norm{W-\widehat W}_\infty\le 8\eta$. This also handles effects
local only in the true frame.

Taking $\eta=c_T\gamma$ and each of the finitely many failure
probabilities sufficiently small proves the upper bounds
\eqref{eq:chain-plus}--\eqref{eq:chain-minus}. For
\eqref{eq:adaptive}, collect the data for $\phi$ and the local
coefficients at one fixed small scale, splitting a stable batch at
each setting as above. Process the corrected means once both angles
are estimated. With thermal data alone, use an extra batch at
$t\asymp N^{-1/2}$ for $a_+$, at cost $O(N/\gamma^2)$ by
\eqref{eq:plateaus}--\eqref{eq:bloch}. The embedding is shared by the batches. Both temperature scales
can be chosen in advance.

\subsection{Information about the hidden angle}

We first separate the answers to the fixed query.
Since $E$ commutes with $W$, the derivative at time zero is the
expectation of $W(-JY_1Z_2)W^\dagger$. For the two inputs it is
\begin{equation}\label{eq:slopes}
 p'_{\rm p}(0)=J\sin(2\phi+2\theta),\qquad
 p'_{\rm b}(0)=J\tau\big(\sin(2\phi+2\theta F)\big).
\end{equation}
Starting at zero angles, change just one by $\delta>0$ small. The
derivative gap is at least $c\delta$ in all four comparisons, since
$\tau F=1/2$ by symmetry. The change of the second time derivative
is at most $C\delta$ uniformly in time. In fact the unconjugated
double commutator is bounded by locality, and the two outer unitaries
change by at most $\delta$. Thus for small enough $z_0$ the gaps
at $z_*=\min\{T,z_0\}$ are at least $c_T\delta$. Take
$\delta=C_T'\gamma$ to make them greater than $2\gamma$, reducing
$\gamma_0$ as needed. The order of these choices matters.
Both probabilities start at $1/2$ and their time derivatives have
modulus at most $J\le2$. If $2z_*\le\gamma$, the constant answer
$1/2$ already suffices.

Consider first a change of $\theta$ from zero to $\delta$, with
$\phi=0$. The relative entropy of a single laboratory thermal sample
to the reference sample is
\begin{align}
 \trdist(W\rho W^\dagger\Vert\rho)
 &=\beta\Tr\big(\rho(W^\dagger K_s W-K_s)\big)\notag\\
 &=\beta J\Tr\big(\rho Z_1Z_2(\cos(2\delta F)-1)\big)
   +\beta\sum_{j=3}^N b_j\Tr\big(\rho X_j(1-\cos(\delta d_j))\big).
 \label{eq:exact-kl}
\end{align}
Here again the sine terms vanish by reality. The first term is at
most $C\beta^2\delta^2\Pr_\beta(F>0)$ in absolute value by
\eqref{eq:amplitude}. Each summand including $\beta$ is bounded
by \eqref{eq:weighted-off} by
$C\beta^2\delta^2 m^{-1}\Pr_\beta(M_z\ge-\sqrt m-2)$,
since $d_j$ vanishes below this threshold. Summing and applying
\eqref{eq:rare} gives
\begin{equation}\label{eq:angle-info}
 \trdist(W\rho W^\dagger\Vert\rho)
 \le C\gamma^2\beta^2 e^{-cN\beta^2}
 \le C'\gamma^2/N .
\end{equation}
In particular the bound at scale $t$ is
$C\gamma^2t^2 e^{-cNt^2}$. The $m^{-1/2}$ bound on a change per flip in
\eqref{eq:clip} cancels the number of transverse terms after squaring.

For a change of $\phi$ alone, the first cosine in
\eqref{eq:exact-kl} becomes $\cos(2\delta)$ and the transverse
sum disappears. The cost in relative entropy is $O(\gamma^2\beta^2)$.
The paired source is exactly unchanged, since a common one-site
rotation on the two copies preserves their symmetric projection.

For the lower bounds we may always supply and disclose
$\beta_s(t)=t$ under both hypotheses for every requested scale
and history. Pad stopped protocols with empty requests.
A uniform per-request relative entropy bound $b$ gives
a final bound $nb$ even for adaptive classical requests with quantum
memory. Include the classical record in the state. Conditional on
a given record the new sample is independent of the retained memory.
The relative entropy of block diagonal states is the relative entropy
of the records plus the mean of the conditional relative entropies
under the first law. Tensor additivity thus gives an increment at
most $b$, and subsequent processing can only decrease it. This
argument also applies by integration to continuous choices of
temperature. A successful prediction on either of the separated
models yields a binary test with both error probabilities at most
$1/3$. Its output relative entropy is bounded below by a positive
constant. This proves the fixed-query lower bounds at one scale
and under adaptive temperature choice.

\subsection{The logarithmic cost of a reusable predictor}
\label{sec:field-packing}

Set $\phi=\theta=0$ and fix all parameters in the interiors of their
intervals. For each $j\ge3$ increase just $h_j$ by $\delta=C_T'\gamma$.
On the queries
\[
 \xi_j=(I+Y_j)/D,\qquad E_j=(I+X_j)/2
\]
the derivative at zero is $-h_j$. Other fields do not contribute.
Two different perturbed models differ on one of these slopes by
$\delta$. Their second derivatives on that query differ by at most
$C_T\delta$ for $|z|\le T$. Indeed the initial double commutators
differ by $O(\delta)$ by locality and their evolutions differ by
$O_T(\delta)$ by Duhamel's formula, since the two Hamiltonians
differ in norm by at most $2\delta$. A common small positive time and
a sufficiently large $C_T'$ separate the models by more than
$2\gamma$. For pure inputs take pure components as in
Section~\ref{sec:lower}.

Each paired source is the same. To bound the thermal information,
put $\psi(u)=\log\Tr e^{-\beta(K_s+uZ_j)}$. Differentiating the
exponential under the trace gives
\[
 \psi''(u)=\beta^2\left(
 \int_0^1\Tr(\rho_u^v Z_j\rho_u^{1-v} Z_j)\,dv
       -(\Tr\rho_u Z_j)^2\right)\le\beta^2,
\]
where $\rho_u$ is the corresponding Gibbs state. The bound follows
in the eigenbasis from the weighted arithmetic-geometric mean
inequality and $Z_j^2=I$. The relative entropy to the unperturbed
model is $\psi(0)-\psi(\delta)+\delta\psi'(\delta)\le
\beta^2\delta^2/2$. Applying the preceding adaptive argument against
the same reference for each label and averaging bounds the mutual
information in the output. Fano's inequality now requires
$c\log N/(t^2\gamma^2)$ systems at one scale and $c\log N/\gamma^2$
with adaptive scales. Combining with the fixed-query bounds
completes the proof of Theorem~\ref{thm:chain}.

\begin{corollary}[Unobserved mismatches in the paired source]
\label{cor:imperfect}
On the chain suppose that with probability $\alpha$ the registers
are prepared from the same draw and otherwise from independent draws.
The matching probability is unknown, constant over independent runs
and satisfies $\alpha\ge\alpha_*>0$. The orders in
Theorem~\ref{thm:chain} are unchanged, with upper-bound constants
allowed to depend on $\alpha_*$.
\end{corollary}
\begin{proof}
The pair state is $\alpha\Omega+(1-\alpha)I/D^2$. In the independent
component $yz$ has conditional mean zero for every pair of control
strings. Thus the \emph{unconditional} score satisfies
$\mathbb E_{\rm mix}[3d_F yz]=\alpha G(\theta)$. The posterior
matching probability given the controls need not equal $\alpha$.
At any one control wire the product of the two measured $Z$ signs
has mean $\alpha/3$. Both expectations are estimable to error
$c\alpha_*\eta$ with $O(\alpha_*^{-2}\eta^{-2})$ pairs. Project the estimated matching probability onto
$[\alpha_*,1]$ before division. The derivative bound then recovers $\theta$ to $O(\eta)$. The other
steps are unchanged. The lower bounds follow already by taking $\alpha=1$.
\end{proof}

\subsection{The thermal cost up to constant factors}\label{sec:sharp}

The exponential bounds in Theorem~\ref{thm:chain} leave open how
much information can be extracted close to the onset of the
rotation. Here we determine the minimax order at a common scale,
including its dependence on the probability of reaching that region.
The upper bound below uses one additional type of measurement,
a joint measurement of several wires within one system.
All upper bounds in Theorem~\ref{thm:chain} retain their Pauli measurement implementation.

Write $M_z$ also for the classical sum of measured signs. At fixed
$N,t$ put
\begin{equation}\label{eq:pstar}
 y=t\sqrt m,\qquad w=1+y,\qquad
 p_s=\Pr_{\beta_s}\{M_z\ge-\sqrt m-4\},\qquad
 p_*=\inf_{\text{chain parameters}}\max_{s=0,1}p_s .
\end{equation}
The infimum includes both inverse temperatures in $[t,2t]$ and
all allowed couplings, with the same couplings in both settings.
For each setting let
\begin{align*}
 \psi_s(\lambda)&=\log\mathbb E_{\beta_s} e^{\lambda M_z},
 &\psi_s'(\lambda_s)&=0,\\
 I_s&=-\psi_s(\lambda_s)-\lambda_s\sqrt m,
 &I_*&=\sup_{\text{chain parameters}}\min_{s=0,1} I_s .
\end{align*}
The generating function is for a projective measurement of $M_z$.
Its numerator is $\Tr(e^{-\beta_s K_s} e^{\lambda M_z})$.
Combining the two exponents would generally change it.

\begin{theorem}[Thermal cost near the onset of the rotation]\label{thm:sharp}
Under the hypotheses of Theorem~\ref{thm:chain}, after decreasing
$t_0$ and increasing the lower bound on $N$ by absolute constants,
\begin{equation}\label{eq:sharp}
  M_-\asymp\frac{1}{\gamma^2t^2}
       \left[L+\frac{1+t^2w^2}{p_*}\right],
 \qquad p_*\asymp w^{-1}e^{-I_*}.
\end{equation}
The constants are uniform in $N,t,\gamma$. Here $M_-$ is
the common-scale cost. In particular
\begin{align}
 I_*&=8y^2-4y+O(1+mt^3),\label{eq:istar}\\
 \log(\gamma^2t^2 M_-)
 &=\max\big\{\log L,\,
 8y^2-4y+\log w+\log(1+t^2w^2)\big\}
 +O(1+mt^3).\label{eq:logsharp}
\end{align}
For a fixed query, $t\to0$ and $mt^2\to\infty$ imply
$\log(\gamma^2t^2 M_-)/(mt^2)\to8$.
\end{theorem}

The number $8$ comes from the upper endpoints $h_j=2$ and
$\beta_s=2t$. It is a coefficient in a joint limit. At fixed positive
$t$ the error $O(mt^3)$ can itself be extensive. In that case
\eqref{eq:sharp} uses the finite-volume quantity $I_*$.
We give the proof in several steps.

\paragraph{The centering tilt.}
Suppress $s$, set $\beta=\beta_s$ and write
$\bar h=m^{-1}\sum_{j=3}^N h_j$. Tilt the law of the signs by
$e^{\lambda M_z-\psi(\lambda)}$ and denote expectation by
$\mathbb E_\lambda^{\rm tilt}$. For $|\lambda|\le 4\beta$,
\eqref{eq:flip} gives
\[
 \mathbb E_\lambda^{\rm tilt}[x_j\mid x_{\ne j}]
 =\lambda\one_{\{j\ge3\}}-\beta H_j(x_{\ne j})+O(\beta^2),
\]
where $H_j$ is the coefficient of $x_j$ in $D_s(x)$ for fixed
other signs. Indeed the odds for plus versus minus are multiplied
by $e^{2\lambda\one_{\{j\ge3\}}}$. Every sign has mean $O(\beta)$
in this range. For a control site the neighbor contributions to the
mean of $H_j$ are therefore $O(\beta)$. Summing gives
\[
 m^{-1}\psi'(\lambda)=\lambda-\beta\bar h+O(\beta^2).
\]
Strict convexity follows from full support. The unique centering
tilt satisfies $\lambda_s=\beta\bar h+O(\beta^2)\asymp t$.
Integrating the derivative and substituting into $I_s$ gives
\[
 I_s=\tfrac12 m(\beta\bar h)^2-\sqrt m\,\beta\bar h
           +O(mt^3+\sqrt m\,t^2).
\]
Here $\sqrt m\,t^2\le C(1+mt^3)$. For $y\ge1$ the displayed
quadratic increases on $[t,4t]$, and $\beta\bar h=4t$ is
simultaneously attainable in both settings. For $y<1$ the
quadratic is bounded. This proves \eqref{eq:istar}.

\paragraph{A local probability estimate under the tilt.}
Let $\nu$ be the centered tilted law. Uniformly in the couplings
and for sufficiently small $t_0$,
\begin{equation}\label{eq:tilt-local}
 \nu\{M_z=l\}\le C/\sqrt m,\qquad
 \nu\{M_z=l\}\ge c/\sqrt m\quad (|l|\le 2\sqrt m,\ l\equiv m\bmod 2).
\end{equation}
We prove this directly, including the lattice scale. We use the
positive product representation of transverse-field spins
\cite{Suzuki}. For general background on large deviations for
quantum spin measurements see \cite{NR,Ogata}. Here we need
bounds for individual lattice masses, uniform over inhomogeneous
parameters and over scales that can vary with the chain length.

Write $D_s$ for the diagonal operator with entries $D_s(x)$ and
$T_x=\sum_j b_j X_j$. Replace $e^{-\beta K_s}$ by
\[
 R_n=\left(e^{-\beta D_s/(2n)}e^{\beta T_x/n}
                            e^{-\beta D_s/(2n)}\right)^n .
\]
Insert the computational basis at the intermediate times. At each
site we have a sequence of signs, called a path, with endpoints
identified in the trace. A transverse step at $j$ has matrix
$e^{\beta b_jX/n}$ with positive entries. Diagonal factors couple
only adjacent paths, with half weights at the endpoints.
The tilt contributes a one-site weight at the observed time on
each control. For fixed $N$ the product formula gives convergence
of every matrix entry. All estimates below are uniform in $n$
except for the explicitly indicated centering step.

Two facts about this representation suffice. First, the paths in
spatial order form an inhomogeneous Markov chain. The weight across
one spatial edge lies between $e^{-2\beta}$ and $e^{2\beta}$.
Given the current path, the next path has weights equal to this edge
factor times a positive function of the next path alone, obtained
by summing everything to its right. After normalization every such
transition dominates $e^{-4\beta}$ times the same probability law
at that edge. Decomposing the transition into this common part
and a remainder shows contraction in total variation by at most
$1-e^{-4\beta}$. Thus the covariance of two observed signs at
distance $k$ is at most $C(1-e^{-4\beta})^k$ in absolute value.
In particular $\operatorname{Var}(M_z)\le Cm$.

Second, condition on all paths except a set of pairwise nonadjacent
control sites. The remaining paths are independent. With the tilt
factor temporarily omitted, write $Q_j(u,v)$ for the one-site
weight obtained by fixing its two endpoints to $u,v$ and summing
the intermediate signs given the exterior paths. We include the
incident diagonal factors in this weight. Every longitudinal
field along this path is bounded, so termwise comparison with
the free transverse path gives
\begin{equation}\label{eq:open-path}
 e^{-C\beta}(e^{\beta b_j X})_{uv}
 \le Q_j(u,v)\le e^{C\beta}(e^{\beta b_j X})_{uv}.
\end{equation}
The bounds also hold with open endpoints. With closed endpoints
and the tilt restored, the two weights are
$e^{\lambda_s u}Q_j(u,u)$. The plus probabilities therefore belong
to $[d,1-d]$ for an absolute $0<d<1/2$.

Leave every other control path unconditioned. Given the exterior,
generate each remaining observed sign from a fair coin with probability
$2d$ and otherwise from the residual law, independently at each site.
Reveal the exterior, the choices of which coins are fair and the
residual outcomes. The conditional sum is $R+S_k$, with $S_k$ the
sum of $k$ independent fair signs and $R$ the conditional mean.
With probability at least $1-e^{-cm}$ we have $k\ge cm$.
Also $\operatorname{Var}(R)\le Cm$. We use the exact centering
tilt also for $R_n$, so for fixed $m$ and all sufficiently large
$n$ the mean of $R$ has modulus at most $\sqrt m$ by convergence.
Consequently $k\ge cm$ and $|R|\le C'\sqrt m$ hold together with
probability bounded below. Conditional on this event, the binomial
mass at $l-R$ is at least $c'/\sqrt m$ throughout the indicated
central range by Stirling's bounds. The parity is automatic.
The global upper bound follows from the maximum binomial mass on
$k\ge cm$ and the exponentially small exceptional probability.
Passing to the limit proves \eqref{eq:tilt-local}.

\paragraph{Returning to the Gibbs law.}
Write $b=\sqrt m/w$ for the band width parameter, distinct
from the transverse fields $b_j$. Since $b^{-1}=t+1/\sqrt m$,
we may assume $b\ge128$ by reducing $t_0$ and increasing the
minimum chain length.
Use the interval
\[
 \mathcal B=\left\{\,\tfrac7{16}\le (M_z+\sqrt m)/b\le\tfrac9{16}\,\right\}.
\]
We claim
\begin{equation}\label{eq:band-mass}
 \Pr_{\beta_s}(\mathcal B)\asymp p_s\asymp e^{-I_s}/w,\qquad
 \mathbb E_{\beta_s} F^2\le C p_s/w^2 .
\end{equation}
At lattice value $l$, undoing the tilt multiplies the mass in
\eqref{eq:tilt-local} by $e^{-I_s-\lambda_s(l+\sqrt m)}$.
On $\mathcal B$ the second exponential factor is bounded above
and below by constants, since $\lambda_s b\le C$. The interval
contains at least $cb$ admissible lattice points. This proves the
lower bound. For $y\ge1$ we have $\lambda_s b\asymp1$, so the
upper bound for $p_s$ follows by summing a geometric series starting
at $l+\sqrt m\ge-4$. Weighting that sum by
$(l+\sqrt m)_+^2/(4m)$ bounds the second moment by
$C e^{-I_s}/(\lambda_s\sqrt m)^3$. For $y<1$ use $|I_s|\le C$,
$w\le2$ and $F^2\le\one_{\{M_z>-\sqrt m\}}$. This proves
\eqref{eq:band-mass}. Taking the larger of the two probabilities
and then the infimum gives the assertion about $p_*$.

\paragraph{Two testing lower bounds.}
Fix couplings and inverse temperatures minimizing $\max_s p_s$,
which is possible by compactness. Varying only $\theta$ does not
change those probabilities. Compare zero angles with
$\theta=\delta=C_T'\gamma$ as in \eqref{eq:slopes}.
Before using the exponential estimate \eqref{eq:rare}, the proof of
\eqref{eq:exact-kl} bounds the relative entropy in each setting by
$C\gamma^2t^2 p_*$. Thus at least $c/(\gamma^2t^2p_*)$ copies are
necessary.

For a second bound, purify the reference sample and apply $W$ on
the system register. The real part of the overlap with the
unrotated purification is
$\Tr(\rho\cos(\delta F))\ge1-C\gamma^2p_*/w^2$
by \eqref{eq:band-mass}. Give the learner $n$ samples from each
of the two fixed sources in advance. They can simulate any $n$
adaptive requests at this common scale. The product purifications
have overlap of modulus at least $1-C'n\gamma^2p_*/w^2$ when
this expression is positive. The trace distance of the samples
is at most the square root of one minus the squared modulus of that
overlap. A test with both errors at most $1/3$ requires trace
distance at least $1/3$. It follows that $n\ge c w^2/(\gamma^2p_*)$.
Together with the $L/(\gamma^2t^2)$ bound already proved, these
estimates give the lower half of \eqref{eq:sharp}.

\paragraph{Measuring the change under a flip.}
Choose a piecewise linear function $g$ which vanishes outside
$[1/4,3/4]$, equals one on $[3/8,5/8]$ and is linear on the two
connecting intervals. Define
\[
 \chi_j=g\big((M_z-Z_j+\sqrt m)/b\big),\quad
 A=\frac1m\sum_{j=3}^N X_j\chi_j,\qquad
 B_1=-\frac{X_1}{\sqrt m}\sum_{j=3}^N Y_j\chi_j .
\]
The subscript in $B_1$ distinguishes this statistic from the
calibration matrix $B$. Both observables are Hermitian since
$\chi_j$ is independent of sign $j$. On its support both choices
of that sign give magnetizations in the linear part of $f$, so
$F(x_j=+1)-F(x_j=-1)=1/\sqrt m$.
Also $\chi_j=1$ throughout $\mathcal B$. With $c_\theta=\cos(\theta/\sqrt m)$
and $s_\theta=\sin(\theta/\sqrt m)$ the Pauli identities give
\begin{equation}\label{eq:AB}
 W^\dagger A W=c_\theta A-s_\theta B_1/\sqrt m,\qquad
 W^\dagger B_1 W=c_\theta B_1+\sqrt m\,s_\theta A .
\end{equation}
Indeed for the $j$th summand the part of the angle independent of
sign $j$ cancels, leaving conjugation by
$\exp(i\theta X_1Z_j/(2\sqrt m))$ on the support of $\chi_j$.
Hereafter $\langle\cdot\rangle$ is in the hidden Gibbs state at
setting $s$. We prove
\begin{equation}\label{eq:AB-moments}
 \langle A\rangle\asymp t p_s,\quad
 \langle B_1\rangle=0,\quad
 \langle A^2\rangle\le C p_s,\quad
 \langle B_1^2\rangle\le C(1+mt^4)p_s .
\end{equation}

For the first moment return to \eqref{eq:open-path} with zero tilt.
For a single site or two nonadjacent sites, condition on all exterior
paths in the closed trace. Write
\[
 z_j=Q_j(+,+)+Q_j(-,-),\qquad a_j(u)=Q_j(u,-u)/z_j .
\]
An insertion flipping site $j$ replaces its closed weight by its
open weight. Thus it contributes $a_j(u)$ for initial sign $u$
before summation over $u$. This follows by expanding
$\Tr(R_n O)=\sum_{x,x'}(R_n)_{x,x'}O_{x',x}$. The exterior paths
are averaged with the closed weights $z_j$ included. Since
$b_j\in[1/4,1/2]$, \eqref{eq:open-path} gives uniformly
\begin{equation}\label{eq:a-j}
 c\beta\le a_j(u)\le C\beta,\qquad
 |a_j(+)-a_j(-)|\le C\beta^2 .
\end{equation}
Indeed both open weights lie between $e^{\pm C\beta}\sinh(\beta b_j)$,
and $z_j$ is comparable to one. Hence
$\langle X_j \chi_j\rangle\asymp\beta\mathbb E_{\beta_s}\chi_j\asymp t p_s$
after taking the product-formula limit. The last comparison uses
\eqref{eq:band-mass} and the support of $\chi_j$. Reality gives
$\langle B_1\rangle=0$. The operator inequality
$A^2\preceq m^{-1}\sum_j \chi_j^2$ proves the third estimate.

For the last estimate expand $B_1^2$. Equal and neighboring indices
contribute $O(p_s)$ in total, by Cauchy--Schwarz applied in the Gibbs
state to $Y_j\chi_j,Y_k\chi_k$ and the prefactor $1/m$. For nonadjacent
$j,k$, fix the exterior paths and write $u=x_j$, $v=x_k$,
$S=\sum_{i\ge3,\,i\ne j,k} x_i$ and $q=(S+\sqrt m)/b$.
The matrix element of $Y_j\chi_jY_k\chi_k$ from $x$ to $x^{jk}$ is
\[
 -uv\,g(q+u/b)\,g(q-v/b).
\]
The relative minus sign in the second argument comes from the
earlier flip at $k$. There is no edge joining $j$ and $k$.
Consequently the conditional trace is the negative product of
\[
 \sum_{u=\pm1}u\,a_j(u)g(q+u/b),\qquad
 \sum_{v=\pm1}v\,a_k(v)g(q-v/b).
\]
By \eqref{eq:a-j} and the Lipschitz bound on $g$, each signed sum
has modulus at most $C\beta(\beta+b^{-1})$. A nonzero factor requires
$S\ge-\sqrt m+b/4-1$, which implies $M_z\ge-\sqrt m-4$ for
\emph{every} completion by the two endpoint signs. Its exterior
probability is bounded by the corresponding closed-path tail.
Taking the limit, summing and dividing by $m$ gives at most
$Cm\beta^2(\beta+b^{-1})^2p_s\le C(1+mt^4)p_s$.
This proves \eqref{eq:AB-moments}. Estimating the cross terms by
absolute values before summing the two signs would lose this bound.

\paragraph{Forming the estimate.}
The worst-case budget may use $p_*$, which depends only on
the specified class and $N,t$. No efficient evaluation of this
infimum is needed for a minimax bound.
Use equal numbers of systems from each setting and average their
laboratory means, denoted by $\mu_A,\mu_B$. With
$\bar p=(p_0+p_1)/2\ge p_*/2$, equations \eqref{eq:AB} and
\eqref{eq:AB-moments} yield
\[
 \mu_A\ge ct\bar p,\qquad
 \frac{\mu_B}{\mu_A}=\sqrt m\tan(\theta/\sqrt m).
\]
Measure $A$ and $B_1$ spectrally on separate copies. Their averaged
second moments in the laboratory are at most $C(1+mt^4)\bar p$,
using $\sqrt m\,|s_\theta|\le|\theta|$ and
$(C_1+C_2)^2\preceq 2(C_1^2+C_2^2)$ for Hermitian summands.
Chebyshev's inequality makes both mean errors at most
$c_T\gamma t\bar p$ with high constant probability using
$O((1+mt^4)/(\gamma^2t^2p_*))$ systems. The ratio then has
error $O(c_T\gamma)$. Apply the 1-Lipschitz inverse
$u\mapsto\sqrt m\arctan(u/\sqrt m)$ and clip to the angle interval.
A nonpositive empirical denominator may be declared a failure.
Estimating $\phi$ and the local terms as before costs
$O(L/(\gamma^2 t^2))$. Since $1+mt^4\asymp1+t^2w^2$,
this proves the upper bound in \eqref{eq:sharp}. Substitution gives
\eqref{eq:logsharp} and completes the proof of
Theorem~\ref{thm:sharp}. \hfill$\square$

\paragraph{What single-qubit Pauli measurements achieve.}
There is a useful simpler bound when the spectral measurements above
are unavailable. Pauli measurements suffice for a thermal budget of
\begin{equation}\label{eq:pauli-sharp}
 \frac{C}{\gamma^2t^2}\left(L+\frac{w^2}{p_*}\right).
\end{equation}
In particular they attain the order in \eqref{eq:sharp} at each
fixed $t>0$, with a comparison constant that can grow as $t$ decreases.

To prove \eqref{eq:pauli-sharp}, estimate $\phi$ on $A_-$ to
accuracy $c_T\gamma/w$. In fresh systems measure the control signs
and keep the band $\mathcal B$, which has probability at least
$c p_*$ in at least one setting. On those systems choose one of
$Y_1 Z_2$ and $Z_1 Z_2$ uniformly, independently of the controls.
For a trial $u\in[-\pi/8,\pi/8]$ use the score
\[
 -Y_1 Z_2\cos(2\widehat\phi+2uF)
 +Z_1 Z_2\sin(2\widehat\phi+2uF),
\]
taking twice the measured summand on each system. Try equal fixed
budgets in the two settings, and use the first setting with enough
hits, retaining a prescribed number. This choice uses only hit
indicators, so the retained observations have the conditional law.
Given the control string, the mean score equals
$r(x)\sin(2(\phi-\widehat\phi)+2(\theta-u)F)$ with $r(x)\asymp t$,
by \eqref{eq:amplitude}. At $\widehat\phi=\phi$ its sign is constant
across the band for given $u$, and the absolute conditional mean on
the band is at least $ct|\theta-u|/w$ since $F\asymp1/w$ there.
The error in $\phi$ changes the mean by at most $Ct|\phi-\widehat\phi|$.

Both score and derivative in $u$ are uniformly bounded. For $k$ hits,
the expected supremum of the centered empirical score is $O(k^{-1/2})$.
Indeed bound it by the absolute centered error at the left endpoint
plus the integral of the absolute centered derivative, and use the
variance bound at each point. Thus $k=C_T w^2/(\gamma^2t^2)$ hits
suffice by Markov's inequality. Minimize the absolute empirical score
and compare with its value at the true angle to obtain $O(c_T\gamma)$
accuracy for appropriate constants. A binomial bound accounts for
all discarded systems. The estimates of the coefficients and the
predictions use the earlier procedure.

\subsection{A homogeneous chain determines the worst-case rate}
\label{sec:pressure}

We can remove the optimization over the inhomogeneous chain in
\eqref{eq:pstar} up to a constant factor. Take $n$ control spins
alone, indexed from 1 to $n$ in this subsection, with open ends
and the same parameter intervals as in \eqref{eq:chain}. Write
\begin{align*}
 H_n&=\sum_{j=1}^n(h_jZ_j-b_jX_j)+\sum_{j=1}^{n-1}g_jZ_jZ_{j+1},
 \qquad M_n=\sum_{j=1}^n Z_j,\\
 Z_n^{\rm tr}(\beta,\lambda)&=2^{-n}\Tr(e^{-\beta H_n}e^{\lambda M_n}),
 \quad G_n(\beta,\lambda)=
 \log Z_n^{\rm tr}(\beta,0)-\log Z_n^{\rm tr}(\beta,\lambda).
\end{align*}
Use a superscript $\circ$ for the homogeneous choice
\begin{equation}\label{eq:extremal-chain}
 h_j=2,\qquad g_j=1/8,\qquad b_j=1/4 .
\end{equation}

\begin{theorem}[Rate and boundary correction]\label{thm:pressure}
The limit $G^\circ(\beta,\lambda)=
\lim_{n\to\infty}G_n^\circ(\beta,\lambda)/n$ is analytic near
the origin. For sufficiently small $t_0$ let $\lambda_\circ(t)$
be the unique maximizer of $G^\circ(2t,\lambda)$ on $[0,8t]$
and put $\kappa(t)=G^\circ(2t,\lambda_\circ(t))$.
Uniformly in the regime of Theorem~\ref{thm:sharp},
\begin{align}
 I_*&=m\kappa(t)-\sqrt m\,\lambda_\circ(t)+O(1),
       \label{eq:pressure-rate}\\
 \kappa(t)&=8t^2-4t^3+O(t^4),\qquad
 \lambda_\circ(t)=4t+O(t^3).\label{eq:pressure-cubic}
\end{align}
In particular, for either prediction task at fixed $0<t\le t_0$,
\begin{equation}\label{eq:fixed-rate}
 \log(\gamma^2t^2 M_-)
 =m\kappa(t)-\sqrt m\,\lambda_\circ(t)+\tfrac32\log m+O_t(1).
\end{equation}
\end{theorem}

Together with \eqref{eq:sharp}, this identifies the thermal cost
up to constant factors using only the homogeneous chain.
It does not identify an exact optimizer of a discrete tail probability
at every finite size. We include the high-temperature expansion
because a volume-order remainder would not justify optimizing one
bond at a time.

\begin{proof}
\emph{Uniform analytic bounds.}
For any interval $J$ write $Z(J)$ for the corresponding normalized
trace with open ends and $Z(\varnothing)=1$. Allow complex parameters
$|\beta|,|\lambda|\le u$ and couplings of modulus at most three.
Expand the two exponentials separately in ordered products of local
terms. Group occurrences into connected components by intersecting
supports. Each component covers an interval $I$ and has a weight
$w_I$ given by the sum of the connected contributions there.
Disjoint components commute and their normalized traces factor.
Interleaving their words within each exponential gives precisely
the multinomial factor converting the common factorial into the
product of the component factorials. Thus $Z(J)$ is the sum of
products of $w_I$ over disjoint intervals in $J$, including the
empty product. Two disjoint intervals may be adjacent.

For $l=|I|$, a connected contribution must use all $l-1$ internal
edges and at least one term. The total absolute weight at degree $k$
is bounded by $(Cul)^k/k!$, by summing the two series at fixed total
degree. Hence for small $u$
\[
 |w_I|\le 2(C'u)^{\max(1,l-1)},
\]
using $k!\ge(k/e)^k$ and $l\le 2k$. The recursion
\[
 Z([i,j])= Z([i+1,j])+
           \sum_{q=i}^j w_{[i,q]}Z([q+1,j])
\]
shows inductively that the ratio of $Z([i,j])$ to the trace with
one endpoint removed is within $1/2$ of one, at either endpoint.
Indeed after division the sum is bounded by
$\sum_{l\ge1}2^{l-1}\,2(C'u)^{\max(1,l-1)}<1/2$.
This proves nonvanishing and bounds the analytic logarithm, chosen
zero at the origin, by $C|J|$.

For a cut into consecutive intervals $J_1,J_2$ the ratio
$Z(J)/(Z(J_1)Z(J_2))$ equals one plus the contributions of a single
connected interval crossing the cut, times the two remaining exterior
traces divided by $Z(J_1)Z(J_2)$. There are at most $l-1$ such
intervals of length $l$, each trace quotient bounded by $2^l$ by
endpoint removal. Thus this ratio is $1+O(u)$, with an analytic
logarithm of size $O(u)$. Cutting on both sides of a site isolates
its one-site trace and at most two corrections. Cauchy's estimate on a
fixed disk in any one coupling now gives a uniform $O(1)$ bound on
the corresponding derivative of $\log Z(J)$, since the coupling
occurs only in the isolated trace or the corrections. For a bond
one cut through that bond suffices. Consequently Taylor remainders
in $\beta,\lambda$ for a local derivative have constants independent
of the volume.

For the homogeneous chain the cut estimate gives
$|G_{n+k}^\circ-G_n^\circ-G_k^\circ|\le C$ on a fixed complex
polydisk. Comparing both $G_n^\circ/n$ and $G_k^\circ/k$ to
$G_{nk}^\circ/(nk)$ bounds their difference by $C/n+C/k$.
This proves analytic convergence and
\begin{equation}\label{eq:surface}
 G_n^\circ=nG^\circ+O(1)
\end{equation}
uniformly there. The same bound for any fixed derivative holds
on a smaller polydisk.

\emph{The signs of three local derivatives.}
Put $u=|\beta|+|\lambda|$. Expansion at the origin gives
\begin{equation}\label{eq:pressure-taylor}
 G_n(\beta,\lambda)
 =\beta\lambda\sum_j h_j-\tfrac n2\lambda^2
   +\beta\lambda\sum_{j=1}^{n-1}g_j
      \big(\lambda-\beta(h_j+h_{j+1})\big)+O(nu^4).
\end{equation}
Indeed the linear traces vanish. With $\tau_n=2^{-n}\Tr$ the
mixed cubic terms use $\tau_n(H_n M_n^2)=2\sum_j g_j$ and
$\tau_n(H_n^2 M_n)=2\sum_j g_j(h_j+h_{j+1})$. The pure thermal
terms cancel and $\tau_n M_n^3=0$. In particular
\begin{align*}
 \partial_{h_j}G_n&=\beta\lambda+O(u^3),\\
 \partial_{g_j}G_n&=\beta\lambda(\lambda-\beta(h_j+h_{j+1}))+O(u^4),\\
 \partial_{b_j}G_n&=-\tfrac23\beta^3\lambda h_j b_j+O(u^5).
\end{align*}
For the last identity all occurrences of $X_j$ must be paired in
a nonzero trace, and at least one tilt insertion is needed.
Terms with only transverse fields have no effect on the normalized
diagonal law. At total degree four the remaining possibility has
two $X_j$ factors, one diagonal term and one tilt insertion. A bond
gives zero by Pauli orthogonality. A field at another site cancels
by factorization in the logarithm. For the one-site contribution
use
\[
 \langle Z_j\rangle=
 -h_j\,\tanh(\beta\sqrt{h_j^2+b_j^2})/\sqrt{h_j^2+b_j^2}
\]
and the term $-\lambda\langle Z_j\rangle$ in $G_n$.
The local analytic bounds above apply to each remainder.

At $\lambda=a\beta$ with $3/4\le a\le9/4$, maximizing over the
allowed parameters first sets every $h_j=2$, because the field
derivatives are positive. Then the bond and transverse derivatives
are negative, so the maximizing chain is \eqref{eq:extremal-chain}.
All signs hold for a common sufficiently small $\beta>0$.
Moreover at fixed $a$,
\[
 \frac{d}{d\beta}
  \big(G_m^\circ(\beta,a\beta)-a\beta\sqrt m\big)
  =m\beta a(4-a)-a\sqrt m+O(m\beta^2).
\]
It is positive on $[t,2t]$ when $y=t\sqrt m$ exceeds an absolute
constant.

\emph{Returning to the original chain.}
By \eqref{eq:pressure-taylor} the limiting second derivative
$\partial_\lambda^2G^\circ$ is $-1+O(u)$. The unique maximizer
near zero is therefore given by $\partial_\lambda G^\circ=0$.
The homogeneous cubic term is
$\beta\lambda(\lambda-4\beta)/8$, whose $\lambda$ derivative
vanishes at $2\beta$. Thus the maximizing tilt is
$2\beta+O(\beta^3)$ and lies inside $[0,8t]$ at $\beta=2t$.
Substitution gives \eqref{eq:pressure-cubic}.

Cutting the bond between wires 2 and 3 changes $-\psi_s(\lambda)$
by $O(t)$ for $0\le\lambda\le8t$. Indeed this bond changes each
positive path weight by a factor between $e^{-\beta_s/4}$ and
$e^{\beta_s/4}$ in both the numerator and denominator. The
first two spins then cancel out of the ratio. In the full chain
$\psi_s''(\lambda)\ge cm$ on this interval, by conditioning on all
but alternating control paths as in \eqref{eq:open-path}. Their
conditionally independent endpoint signs have variances bounded
below. The estimate passes to the limit in the product formula.

For large $y$, evaluate $I_s$ at its centering tilt
$\lambda_s=a\beta_s$, for which $a\in[3/4,9/4]$ by the centering
estimate in Section~\ref{sec:sharp}. Cutting, optimizing the
couplings, increasing $\beta_s$ to $2t$ at fixed $a$ and using
\eqref{eq:surface} gives
\[
 I_s\le mG^\circ(2t,2at)-2at\sqrt m+O(1)
 \le m\kappa(t)-\lambda_\circ(t)\sqrt m+O(1).
\]
The last inequality uses the uniform negative curvature, since
$-cm v^2+\sqrt m\,|v|$ is bounded above.
For the reverse bound use the homogeneous controls and both
$\beta_s=2t$. For any $\lambda\in[0,8t]$,
\[
 -\psi_s(\lambda)-\lambda\sqrt m
 \le I_s-c'm(\lambda-\lambda_s)^2+\sqrt m\,|\lambda-\lambda_s|
 \le I_s+C.
\]
Take $\lambda=\lambda_\circ(t)$ and cut again. This proves the
matching bound in both settings simultaneously. For bounded $y$
both sides of \eqref{eq:pressure-rate} are bounded by
\eqref{eq:istar} and \eqref{eq:pressure-cubic}. Finally at fixed
$t>0$ one has $\kappa(t)>0$ and
$w(1+t^2w^2)\asymp_t m^{3/2}$. Equation~\eqref{eq:sharp} now
gives \eqref{eq:fixed-rate}.
\end{proof}

\section{Depth of the embedding}\label{sec:depth}

The rotation in \eqref{eq:embedding} depends on a global observable.
We quantify this dependence using one- and two-qubit gates with
unrestricted connectivity, arbitrary one-qubit rotations and clean
work qubits returned to zero. Depth refers to the embedding alone.

\subsection{Circuits with unrestricted connectivity}

\begin{proposition}\label{prop:depth}
The embedding \eqref{eq:embedding} has an exact circuit of depth
$O(\log N)$ with $O(N)$ work qubits and $O(N)$ gates. For
$\theta\ne0$ any exact circuit in this model has depth at least
$\lceil\log_2(N-1)\rceil$.
\end{proposition}
\begin{proof}
Compute the number of plus signs on the $m$ controls reversibly.
Here is a depth and space count for this step. Regard the bits as
rows of width one. Group rows in triples, reducing each triple to
two rows by computing the sum bit and shifted carry bit separately
at each position. Each full adder writes into fresh zeros with a
constant number of controlled NOT and Toffoli gates. A Toffoli
admits a constant size decomposition into one- and two-qubit gates
\cite{Barenco}. The inputs are kept for reversal. At level $l$
the width is at most $l+1$, and the row count is at most
$m(2/3)^l+2$ by the recurrence $r\mapsto r-\lfloor r/3\rfloor$.
Stop once two rows remain. This takes $O(\log m)$ levels, with
$O(m)$ total bit operations by summing the width times the row
count. A ripple addition on the last two rows takes $O(\log m)$
depth. The same depth suffices for comparison with the two rounded count
thresholds of the clipped function.

On each of its three ranges $F$ is affine in the count. Apply the
range-dependent offset and on the middle range one controlled
rotation for each bit of the count, with its binary place value.
The rotations share a target and take $O(\log m)$ depth in sequence.
Reverse the work computation. All steps act coherently on basis
superpositions. Conversely $W^\dagger Z_1 W$ depends on wire 1 and
on each of the $m$ controls. For each control, set the sum of the other control signs to
zero for odd $m$ and one for even $m$. Flipping the chosen sign
then changes $F$. The change in the Pauli rotation angle is nonzero
and at most $2|\theta|\le\pi/4$ in modulus. A depth-$r$ backwards light cone has at most $2^r$
inputs. Taking the matrix element on the initial work state cannot
enlarge this support. This gives the lower bound.
\end{proof}

There is also a statistical obstruction at bounded depth. It applies
to a whole family of circuits and uses the control known in the chain
example. It does not require learning the circuit.

\begin{proposition}[Bounded depth at sufficiently high temperature]
\label{prop:shallow}
Suppose a bounded-degree two-body hidden model with bounded coefficients
and $\tau H^2\ge c_1N$ is embedded by an unknown circuit of depth
at most a fixed $r$ in the preceding gate model. Suppose the
laboratory control is the known Pauli $Z_2$ and the inverse temperatures
belong to $[t,2t]$. For all sufficiently large $N$ and
$0<t\le t_0(r)$, thermal samples alone suffice for uniform prediction with
$O_{r,T}(\log(2N)/(t^2\gamma^2))$ copies using single-qubit Pauli
measurements.
\end{proposition}
\begin{proof}
Each embedded term has support at most $k=2^{r+1}$ by the forward
light cone, taking the work-state matrix element as needed. Each
output wire belongs to the cones of at most $O_r(1)$ terms by the
backwards bound. Expanding on each support gives a sum of bounded
weight and bounded incidence, with coefficients bounded in terms of
the local bounds and $r$. The same reasoning gives support at most
$2^r$ for any true one-site effect.

Measure each wire in an independent uniform Pauli basis. For any
word of weight $l\le k$, multiply its outcome product by $3^l$ if
all bases on its support match and use zero otherwise. This gives
unbiased bounded estimates simultaneously for $O_r(N^k)$ possible
words as in local shadow estimation \cite{HKP}. Hoeffding and a
union bound give maximum error $c_{r,T}t\gamma$ at the stated cost.
For each exponent minimize the maximum moment residual over
all measured words, fitting on the compact union of candidate
lists with the indicated support and incidence bounds and
coefficient magnitudes at most $C_rt$. Applying
Lemma~\ref{lem:thermal-inverse} on each union with the truth gives
the same order of coefficient error. Since there are $O_r(N)$
nonzero words and $\tau H^2\ge c_1N$, some coefficient outside $Z_2$
has constant magnitude bounded away from zero for large $N$.
Use the largest fitted such coefficient in the baseline exponent
for the temperature ratio, then take the difference at $Z_2$ to
calibrate exactly as in the chain. Finally Lemma~\ref{lem:local-motion}
applies with the initial indicator $\one_{\{i=o\}}$ in its proof
replaced by $\one_{\{i\in\supp E\}}$, summing over at most $2^r$
initial sites.
This proves the result for sufficiently small $c_{r,T}$.
\end{proof}

\subsection{Depth necessary for an exponential statistical separation}

The high-temperature threshold in Proposition~\ref{prop:shallow}
depends on the depth. We now keep that threshold uniform as the depth
grows. We compare the two logarithms directly, even though they can be
local in different frames. The comparison is related to the thermal
variance method of \cite{AAKS}. We isolate a Pauli coefficient by
averaging only on subsets of individual circuit cones.

\begin{theorem}[A depth bound uniform in the embedding]\label{thm:depth}
In the setting of Theorem~\ref{thm:general}, restrict the possible
embeddings to depth at most $r$, and suppose $S_0$ exceeds the
constant in Lemma~\ref{lem:cal-stab} or the baseline inverse temperature
is known. For a sufficiently small $t_0$ independent of $r$,
thermal samples alone and single-qubit Pauli measurements suffice
for uniform prediction with
\begin{equation}\label{eq:depth-cost}
 n_-\le \frac{C N^4\log(2N)}{\gamma^2t^2}
              \exp\!\big(C(2^r+t4^r)\big).
\end{equation}
For a line of nearest-neighbor gates, if the physical interactions
are nearest neighbors in the same input data order, $2^r+t4^r$ can be
replaced by $1+r$. Data occupy the same positions before and
after the circuit and clean work wires may be interspersed.
\end{theorem}

\begin{proof}
Write $s=2^r$ within this proof. Compare two admissible models at
the same thermal setting. Let $K,K'$ be their traceless laboratory
exponents, so that $\rho=e^{-K}/\Tr e^{-K}$ and
$\sigma=e^{-K'}/\Tr e^{-K'}$. Put
\[
 \Delta=K'-K,\quad d_\Delta=\norm{\Delta}_\infty,\quad
 L_0=\log\rho-\log\sigma=\Delta+c_0'I,\quad
 \mathcal J=\Tr((\rho-\sigma)L_0).
\]
The eigenvalue perturbation bound on the two log partition
functions gives $|c_0'|\le d_\Delta$. Write $a$ for the largest
absolute Pauli coefficient of $\Delta$. We may assume $a>0$.

\emph{Step 1. Local tests of the logarithm.}
For unitaries $X,Y$ supported on at most $h$ sites each in the
first model's hidden frame, we claim
\begin{equation}\label{eq:weighted-entropy}
 |\Tr(\rho X L_0 Y)|^2
 \le C \mathcal J e^{Cth}(1+d_\Delta).
\end{equation}
Let $p_i,q_j$ be the eigenvalues in orthonormal eigenbases
$v_i,w_j$ of $\rho,\sigma$, and
$\ell_{ij}=\log p_i-\log q_j$. For
$M_0=Y\rho X\rho^{-1/2}$ the trace being tested is
\[
 \sum_{i,j}\sqrt{p_i}\,\ell_{ij}
       \langle v_i,w_j\rangle\langle w_j,M_0v_i\rangle.
\]
For positive $p,q$,
$(p-q)\log(p/q)\ge p|\log(p/q)|^2/(1+|\log(p/q)|)$
by $1-e^{-u}\ge u/(1+u)$ and $e^u-1\ge u$ for $u\ge0$.
Summing the left side with weights $|\langle v_i,w_j\rangle|^2$
gives $\mathcal J$, the symmetrized relative entropy.
Weighted Cauchy--Schwarz thus bounds the squared trace by
\begin{align*}
 &\mathcal J\sum_{i,j}(1+|\ell_{ij}|)
                         |\langle w_j,M_0v_i\rangle|^2\\
 &\qquad\le\mathcal J\norm{M_0}_{S_2}
    \left(\norm{M_0}_{S_2}+
           \norm{M_0\log\rho-\log\sigma\,M_0}_{S_2}\right).
\end{align*}
The last inequality uses Cauchy--Schwarz on the absolute logarithmic
gaps. This step avoids taking a maximum over the full energy range.

For any $B_0$ on $l\ge1$ hidden sites of the first model, the
nested commutator count in Lemma~\ref{lem:flip} gives
\begin{equation}\label{eq:modular-local}
 \norm{\rho^{1/2}B_0\rho^{-1/2}}_\infty
 \le \norm{B_0}_\infty\sum_{k\ge0}\binom{l+k-1}{k}(Ct)^k
 \le e^{C'tl}\norm{B_0}_\infty .
\end{equation}
Indeed the $j$th bracket has at most $C(l+j-1)$ choices with
coefficients $O(t)$. Sum the series with $Ct_0<1/2$.
Factor $M_0=Y\rho^{1/2}(\rho^{1/2}X\rho^{-1/2})$.
Since $\norm{\rho^{1/2}}_{S_2}=1$, \eqref{eq:modular-local} gives
$\norm{M_0}_{S_2}\le e^{Cth}$. Each of $[\log\rho,X]$ and
$[\log\rho,Y]$ has norm $O(th)$ and support on $O(h)$ sites, by
bounded degree in that frame. Applying the product rule to $M_0$
and using \eqref{eq:modular-local} also on $[\log\rho,X]$ gives
$\norm{[\log\rho,M_0]}_{S_2}\le Cth e^{Cth}$. Finally,
\[
 M_0\log\rho-\log\sigma\,M_0=[M_0,\log\rho]+L_0 M_0,
 \qquad \norm{L_0}_\infty\le 2d_\Delta .
\]
This proves \eqref{eq:weighted-entropy} with a changed constant.

\emph{Step 2. Recovering a coefficient without taking a union of cones.}
Every physical term of either exponent is supported after embedding
in a forward cone $C_j$ of at most $2s$ output data wires. The label
$j$ here runs over the original terms of both models before Pauli
expansion. Each output wire lies in at most $Cs$ cones by the
backwards bound and bounded incidence. Conjugating a laboratory
observable on $k$ wires back into the first hidden frame increases
its support to at most $ks$. These statements hold with work qubits.
The clean work subspace is invariant under the full circuit and
its inverse, so the data operator in either direction is obtained
by taking a clean work-state matrix element, which cannot enlarge
support.

Take a nonidentity laboratory word $P$ attaining $a$, of support
$S$. Write $T_i$ for the average over the four Pauli conjugations
on wire $i$, $T_S=\prod_{i\in S}T_i$, and $\mathcal I$ for the
identity map. Complete averaging gives
\begin{equation}\label{eq:restricted-twirl}
 \tau(P\Delta)I
 =\prod_{i\notin S}\big(\mathcal I+(T_i-\mathcal I)\big)T_S(P L_0)
 =\sum_{R\in\mathcal R}
       \left(\prod_{i\in R}(T_i-\mathcal I)\right)T_S(P L_0),
\end{equation}
where $\mathcal R=\bigcup_{j:S\subseteq C_j}2^{C_j\setminus S}$
is a union of power sets, counting each subset only once.
To see the restriction, $T_S$ kills the scalar part multiplied by
$P$ and every term whose cone misses a site of $S$. On a surviving
term the factor $T_i-\mathcal I$ vanishes for $i$ outside its cone.
Thus only subsets in $\mathcal R$ can contribute.

For each $R$ the expanded map is a signed combination of
$L_0\mapsto X L_0 Y$, with coefficient absolute sum at most
$2^{|R|}$. Both unitaries are supported on $S\cup R$ within a
single cone. Since $S$ contains a wire, at most $Cs$ cones contain
$S$, and $\sum_{R\in\mathcal R}2^{|R|}\le Cs\,3^{2s}$.
Taking the $\rho$ expectation in \eqref{eq:restricted-twirl}
and applying \eqref{eq:weighted-entropy} with $h\le2s^2$ yields
\begin{equation}\label{eq:twirl-cost}
 a^2\le C e^{C(s+ts^2)}(1+d_\Delta)\mathcal J .
\end{equation}

\emph{Step 3. From local readout to prediction.}
There are at most $C N4^{2s}$ possible nonzero coefficients on
the union of these particular cones. If all laboratory Pauli
means of weight at most $2s$ differ by at most $u$, then
\[
 \mathcal J=\Tr((\rho-\sigma)\Delta)\le CN4^{2s}a u,
 \qquad d_\Delta\le CN4^{2s}a .
\]
Combining with \eqref{eq:twirl-cost} and dividing by $a$ gives
\[
 d_\Delta\le C N^2 e^{C(s+ts^2)}u(1+d_\Delta).
\]
Set $u=c_T\gamma t N^{-2} e^{-C'(s+ts^2)}$ with $C'$ large
and $c_T$ small. The factor multiplying $1+d_\Delta$ is at most
$1/2$, and absorption gives $d_\Delta\le C c_T\gamma t$.

Estimate all words of weight at most $\min(2s,N)$ in both settings
to error $u/2$ by the randomized Pauli measurements in
Proposition~\ref{prop:shallow}. The logarithm of the measurement
list size is $O(s\log(2N))$ and each sample is bounded by $3^{2s}$.
Choose any admissible common model with both sets of residuals
at most $u/2$. On the success event one exists, and its two
exponents meet Lemma~\ref{lem:cal-stab}. Hoeffding's inequality
gives \eqref{eq:depth-cost}.

On the aligned line each forward cone of a one-site or nearest-neighbor
term is contained in an interval of $O(1+r)$ consecutive data indices.
Indeed the data index can change by at most $r$ in $r$ layers, even
with interspersed work qubits. There are $O(1+r)$ cones containing
a fixed output wire. The preimage in the first model of a subset of
any one such interval is still confined to $O(1+r)$ data indices.
Hence both the cone size and $h$ in Step 2 are $O(1+r)$, and the
measurement list uses only weights $O(1+r)$. This proves the line
estimate.
\end{proof}

\begin{corollary}[Depth orders for an exponential gap]\label{cor:sharpdepth}
At fixed sufficiently small positive inverse temperature scale and
fixed small error, a thermal copy lower bound $\exp(cN)$ under the
hypotheses of Theorem~\ref{thm:depth} requires
$r\ge \tfrac12\log_2 N-O(1)$ with unrestricted connectivity and
$r=\Omega(N)$ on the aligned line. Both depth orders are attained
by a subfamily of Theorem~\ref{thm:chain}, even for one fixed query.
\end{corollary}
\begin{proof}
Taking logarithms in \eqref{eq:depth-cost} gives
$2^r+t4^r\ge c'N$ for large $N$, forcing $4^r\ge c''N$.
On the line the same argument gives $1+r\ge c'N$.
For the examples, fix interior couplings in \eqref{eq:chain},
$S_0=\tau H^2\asymp N$, $B=Z_2$, $\ell=1$ and $\phi=0$.
Varying only $\theta$ preserves the variance window and suffices
for the exponential lower bound by \eqref{eq:angle-info}.
Proposition~\ref{prop:depth} gives the first construction. On a line, place the count computation
in a balanced binary tree of contiguous blocks, allocating
$O(1+\log k)$ clean bits at a node with $k$ leaves for the sum and
addition workspace. The total space inside each such block is $O(k)$
by summing over levels, and the leaves are in data order.
At each level bring the two child counts next to the parent workspace
by a predetermined permutation of the block. Any such permutation
can be routed in $O(k)$ layers by odd-even transposition, swapping
according to the known destination labels \cite{ACG}. Add reversibly with a
ripple circuit on $O(1+\log k)$ adjacent wires, at worst
$O((1+\log k)^2)$ depth by moving operands with swaps. Undo the
permutation. Blocks at a level are disjoint and the level costs sum
to $O(N)$. Moving the final count to the target, applying the
comparisons and rotations and reversing the computation also costs
$O(N)$ layers. We may pad the list of summands with zero bits to a power of two. All data positions and work bits are restored apart from
the prescribed rotation.
\end{proof}
\section{Discussion}

The two preparations answer different questions. In the chain, thermal
samples determine local parameters and the rotation on the lower
magnetization plateau. The paired preparation compares the rotation
on two magnetizations drawn in the same run. Their typical difference
persists when the thermally observed magnetization almost always lies
on one plateau. Equation~\eqref{eq:exact-kl} quantifies the information
in the thermal coherences that a joint measurement could use. The
bound survives because the square of the angle change per flip is
$O(1/N)$.

Theorem~\ref{thm:pressure} also shows why the two plateaus
alone give a coarse upper bound. At fixed $t$ the location where
the rotation begins contributes a term of order $\sqrt m$ to the
logarithm of the cost. Moving the observation window to the far
plateau can therefore be expensive even at the same leading rate.

The comparison concerns access to different physical preparations.
A single register of the auxiliary source contains no information
about the embedding. Two independent draws would also be useless.
Obtaining two registers from the same draw assumes a source with
that capability. We have charged for the registers but have assigned
no cost to building the source or cooling the system. In particular a
constant number of copies can still require reading a linear number
of wires. Even in the chain we allow unrestricted classical computation
on the measured data and query descriptions.

\paragraph{Data, code and reproducibility.}
No experimental data are used. The accompanying Python~3 script
\texttt{RD02\_Transverse\_Checks\_v2.py} uses NumPy. The supplement
includes the output of a reference run. The script evaluates \eqref{eq:slopes},
\eqref{eq:bloch}, \eqref{eq:pair}, \eqref{eq:cosine} and
\eqref{eq:exact-kl} by dense matrices or enumeration. It samples
coefficients uniformly from the indicated intervals using seed
20261225, with $\phi=0.073$ and $\theta=0.23$. At time $0.04$ the
probability differences from the model with the same $\phi$ and
$\theta=0$ are as follows. The last column depends only on the
paired control distribution.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & $\Delta p_{\rm p}$ & $\Delta p_{\rm b}$ & $\mathbb E (F_1-F_2)^2$\\
\midrule
5 & 0.029569 & 0.015110 & 0.171629\\
6 & 0.017860 & 0.009077 & 0.217593\\
7 & 0.029660 & 0.015150 & 0.171440\\
\bottomrule
\end{tabular}
\end{center}
The code also checks the correction for an unknown matching
probability. At $N=6,8$ it tests \eqref{eq:AB}, the second-moment
expansion and the centering tilt. At these sizes the padded event
in \eqref{eq:pstar} has probability one, so the code also tests
the active event and $F^2$. With five controls it checks the
coefficients in \eqref{eq:pressure-taylor} and all three local
derivative expansions. On five laboratory wires it checks
\eqref{eq:restricted-twirl} and the weighted spectral inequalities
in the proof of Theorem~\ref{thm:depth}. These finite-size tests
check algebra only. They do not estimate asymptotic sample counts.

\paragraph{Open questions.}
For arbitrary embeddings there remains a polynomial gap between the
bounds on $n_+$ and a gap in the exponential rates on $n_-$. The
packing uses simultaneous queries. Determining the minimax cost of
one specified query over the full orbit is a separate problem.
The depth lower bound for the unrestricted gate model has a
leading coefficient of $1/2$ in front of $\log_2 N$. Its optimal
coefficient is unknown. For the chain, the logarithmic-depth embedding uses unrestricted
connectivity and a specified angle profile. It would be useful to
determine how robust the separation is to an unknown profile,
other gate geometries and correlated local preparation errors.

For freely varying stationary populations, \cite{Stationary}
treats exact identifiability in known local coordinates.
The corresponding finite-sample prediction problem with hidden
coordinates remains open under suitable nondegeneracy and
calibration assumptions. Stationarity alone leaves every
generator compatible with the maximally mixed state.

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\end{document}